\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{s2-flows}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{s2-flows}{Author block patch failed}{}}
\makeatother
\usepackage{enumitem,needspace}
\usepackage[numbers,square]{natbib}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000\relax}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}
\AtBeginDocument{%
  }
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{conjecture}{conjecture}{conjectures}
\setcitestyle{numbers,square}

\AtBeginDocument{\everydisplay\expandafter{\the\everydisplay
  \ifnum\value{page}=3 \postdisplaypenalty=10000\fi
  \ifnum\value{page}=16 \postdisplaypenalty=10000\fi}}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\advance\@gp@lastnote\@ne
    \expandafter\@gp@storenote\expandafter{\number\@gp@lastnote}%
    \kern -\@pagedp
    \nointerlineskip
    \hb@xt@\columnwidth{%
      \ifPDFTeX
        \pdfsavepos
        \edef\@gp@writepos{\noexpand\write\noexpand\@auxout{%
          \string\gpmarginpos{\number\@gp@lastnote}{\number\@pageht}%
          {\noexpand\number\noexpand\c@page}%
          {\noexpand\the\noexpand\pdflastypos}}}%
        \@gp@writepos
      \fi
      \hss}%
    \marks\@gp@notemarks{\number\@gp@lastnote}%
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newmarks\@gp@notemarks
\newcount\@gp@lastnote
\newcount\@gp@nextnote
\@gp@nextnote=\@ne
\newcommand{\gpmarginpos}[4]{%
  \expandafter\gdef\csname gp@y@#1@#2@#3\endcsname{#4}}
\def\@gp@storenote#1{%
  \expandafter\newbox\csname gp@box@#1\endcsname
  \expandafter\xdef\csname gp@anchor@#1\endcsname{%
    \noexpand\@gp@anchor{#1}{\number\@pageht}{\number\c@page}}%
  \global\setbox\csname gp@box@#1\endcsname=\hb@xt@\columnwidth{%
    \ifnum\@tempcnta >\z@
      \hskip\columnwidth \hskip\marginparsep
    \else
      \hskip-\marginparsep \hskip-\marginparwidth
    \fi
    \box\@marbox \hss}}
\def\@gp@anchor#1#2#3{%
  \@ifundefined{gp@y@#1@#2@\number\c@page}{%
    \ifnum#3=\c@page \vskip#2sp\relax\else\vskip\topskip\fi
  }{%
    \vskip\dimexpr\paperheight-\pdfvorigin-\voffset
      -\topmargin-\headheight-\headsep
      -\csname gp@y@#1@#2@\number\c@page\endcsname sp\relax
  }}
\def\@gp@collectnotes{%
  \ifnum\@gp@nextnote>0\botmarks\@gp@notemarks\relax\else
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \csname gp@anchor@\number\@gp@nextnote\endcsname
        \box\csname gp@box@\number\@gp@nextnote\endcsname
        \vss}}%
    \global\advance\@gp@nextnote\@ne
    \@gp@collectnotes
  \fi}
\apptocmd{\@makecol}{%
  \@gp@collectnotes
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{s2-flows}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@Ab10\endcsname{%
  M.~Abouzaid.
  \href{https://doi.org/10.1007/s10240-010-0028-5}{%
    \emph{A geometric criterion for generating the Fukaya category}}.
  Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{112} (2010), 191--240.}
\expandafter\def\csname paper@AS26\endcsname{%
  AI-Slop, communicated by N.~Ulyanov.
  \href{https://github.com/gexahedron/unit-vector-flows-lean}{%
    \emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs
    (unfurled edition)}}.
  Manuscript with a formalization in Lean~4 (2026).}
\expandafter\def\csname paper@Al08\endcsname{%
  P.~Albers.
  \href{https://doi.org/10.1093/imrn/rnm134}{%
    \emph{A Lagrangian Piunikhin--Salamon--Schwarz morphism and two
    comparison homomorphisms in Floer homology}}.
  Int. Math. Res. Not. IMRN \textbf{2008}, Art.~ID rnm134, 56~pp.}
\expandafter\def\csname paper@Au07\endcsname{%
  D.~Auroux.
  \href{https://arxiv.org/abs/0706.3207}{%
    \emph{Mirror symmetry and $T$-duality in the complement of an
    anticanonical divisor}}.
  J.~G\"okova Geom. Topol. GGT \textbf{1} (2007), 51--91.}
\expandafter\def\csname paper@AB00\endcsname{%
  L.~L.~Avramov and R.-O.~Buchweitz.
  \href{https://doi.org/10.1007/s002220000090}{%
    \emph{Support varieties and cohomology over complete intersections}}.
  Invent. Math. \textbf{142} (2000), 285--318.}
\expandafter\def\csname paper@BJJ83\endcsname{%
  J.-C.~Bermond, B.~Jackson and F.~Jaeger.
  \href{https://doi.org/10.1016/0095-8956(83)90056-4}{%
    \emph{Shortest coverings of graphs with cycles}}.
  J.~Combin. Theory Ser.~B \textbf{35} (1983), 297--308.}
\expandafter\def\csname paper@BC09\endcsname{%
  P.~Biran and O.~Cornea.
  \href{https://doi.org/10.2140/gt.2009.13.2881}{%
    \emph{Rigidity and uniruling for Lagrangian submanifolds}}.
  Geom. Topol. \textbf{13} (2009), 2881--2989.}
\expandafter\def\csname paper@BC12\endcsname{%
  P.~Biran and O.~Cornea.
  \href{https://doi.org/10.2140/gt.2012.16.963}{%
    \emph{Lagrangian topology and enumerative geometry}}.
  Geom. Topol. \textbf{16} (2012), 963--1052.}
\expandafter\def\csname paper@BCR98\endcsname{%
  J.~Bochnak, M.~Coste and M.-F.~Roy.
  \href{https://doi.org/10.1007/978-3-662-03718-8}{%
    \emph{Real algebraic geometry}}.
  Ergeb. Math. Grenzgeb. (3), vol.~36, Springer-Verlag, Berlin, 1998.}
\expandafter\def\csname paper@Bo83\endcsname{%
  A.~Bouchet.
  \href{https://doi.org/10.1016/0095-8956(83)90041-2}{%
    \emph{Nowhere-zero integral flows on a bidirected graph}}.
  J.~Combin. Theory Ser.~B \textbf{34} (1983), 279--292.}
\expandafter\def\csname paper@Bu10\endcsname{%
  L.~Buhovsky.
  \href{https://doi.org/10.1142/S1793525310000240}{%
    \emph{The Maslov class of Lagrangian tori and quantum products in
    Floer cohomology}}.
  J.~Topol. Anal. \textbf{2} (2010), 57--75.}
\expandafter\def\csname paper@Ch04\endcsname{%
  R.~Chiang.
  \href{https://doi.org/10.1155/S1073792804133102}{%
    \emph{New Lagrangian submanifolds of $\mathbb{CP}^n$}}.
  Int. Math. Res. Not. \textbf{2004}, no.~45, 2437--2441.}
\expandafter\def\csname paper@Cho08\endcsname{%
  C.-H.~Cho.
  \href{https://doi.org/10.1016/j.geomphys.2008.06.003}{%
    \emph{Non-displaceable Lagrangian submanifolds and Floer cohomology
    with non-unitary line bundle}}.
  J.~Geom. Phys. \textbf{58} (2008), 1465--1476.}
\expandafter\def\csname paper@CHL17\endcsname{%
  C.-H.~Cho, H.~Hong and S.-C.~Lau.
  \href{https://doi.org/10.4310/jdg/1493172094}{%
    \emph{Localized mirror functor for Lagrangian immersions, and
    homological mirror symmetry for $\mathbb{P}^1_{a,b,c}$}}.
  J.~Differential Geom. \textbf{106} (2017), 45--126.}
\expandafter\def\csname paper@CHL19\endcsname{%
  C.-H.~Cho, H.~Hong and S.-C.~Lau.
  \href{https://doi.org/10.1016/j.geomphys.2018.11.006}{%
    \emph{Localized mirror functor constructed from a Lagrangian torus}}.
  J.~Geom. Phys. \textbf{136} (2019), 284--320.}
\expandafter\def\csname paper@CO06\endcsname{%
  C.-H.~Cho and Y.-G.~Oh.
  \href{https://doi.org/10.4310/AJM.2006.v10.n4.a10}{%
    \emph{Floer cohomology and disc instantons of Lagrangian torus fibers
    in Fano toric manifolds}}.
  Asian J.~Math. \textbf{10} (2006), 773--814.}
\expandafter\def\csname paper@Co75\endcsname{%
  G.~E.~Collins.
  \href{https://doi.org/10.1007/3-540-07407-4_17}{%
    \emph{Quantifier elimination for real closed fields by cylindrical
    algebraic decomposition}}.
  In \emph{Automata theory and formal languages}, Lecture Notes in
  Comput. Sci. \textbf{33}, Springer, Berlin, 1975, 134--183.}
\expandafter\def\csname paper@Dy11\endcsname{%
  T.~Dyckerhoff.
  \href{https://doi.org/10.1215/00127094-1415869}{%
    \emph{Compact generators in categories of matrix factorizations}}.
  Duke Math.~J. \textbf{159} (2011), 223--274.}
\expandafter\def\csname paper@Ei80\endcsname{%
  D.~Eisenbud.
  \href{https://doi.org/10.1090/S0002-9947-1980-0570778-7}{%
    \emph{Homological algebra on a complete intersection, with an
    application to group representations}}.
  Trans. Amer. Math. Soc. \textbf{260} (1980), 35--64.}
\expandafter\def\csname paper@EP09\endcsname{%
  M.~Entov and L.~Polterovich.
  \href{https://doi.org/10.1112/S0010437X0900400X}{%
    \emph{Rigid subsets of symplectic manifolds}}.
  Compos. Math. \textbf{145} (2009), 773--826.}
\expandafter\def\csname paper@EL15\endcsname{%
  J.~D.~Evans and Y.~Lekili.
  \href{https://doi.org/10.1007/s00029-014-0171-9}{%
    \emph{Floer cohomology of the Chiang Lagrangian}}.
  Selecta Math. (N.S.) \textbf{21} (2015), 1361--1404.}
\expandafter\def\csname paper@EL19\endcsname{%
  J.~D.~Evans and Y.~Lekili.
  \href{https://doi.org/10.1090/jams/909}{%
    \emph{Generating the Fukaya categories of Hamiltonian
    $G$-manifolds}}.
  J.~Amer. Math. Soc. \textbf{32} (2019), 119--162.}
\expandafter\def\csname paper@Fr08\endcsname{%
  U.~Frauenfelder.
  \href{https://doi.org/10.1007/s11784-008-0078-1}{%
    \emph{Gromov convergence of pseudoholomorphic disks}}.
  J.~Fixed Point Theory Appl. \textbf{3} (2008), 215--271.}
\expandafter\def\csname paper@Fu02\endcsname{%
  K.~Fukaya.
  \href{https://doi.org/10.1090/conm/309/05341}{%
    \emph{Floer homology for families---a progress report}}.
  In \emph{Integrable systems, topology, and physics}, Contemp. Math.
  \textbf{309}, Amer. Math. Soc., Providence, RI, 2002, 33--68.}
\expandafter\def\csname paper@GKMRR25\endcsname{%
  L.~G\'aborik, S.~Kurz, G.~Mazzuoccolo, J.~Rajn\'ik and F.~Rieg.
  \href{https://arxiv.org/abs/2510.22234}{%
    \emph{Manhattan and Chebyshev flows}}.
  arXiv:2510.22234 (2025).}
\expandafter\def\csname paper@HMM26\endcsname{%
  H.~Houdrouge, B.~Miraftab and P.~Morin.
  \href{https://arxiv.org/abs/2602.21526}{%
    \emph{2-dimensional unit vector flows}}.
  arXiv:2602.21526 (2026).}
\expandafter\def\csname paper@Ja79\endcsname{%
  F.~Jaeger.
  \href{https://doi.org/10.1016/0095-8956(79)90057-1}{%
    \emph{Flows and generalized coloring theorems in graphs}}.
  J.~Combin. Theory Ser.~B \textbf{26} (1979), 205--216.}
\expandafter\def\csname paper@Ja07\endcsname{%
  K.~Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{%
    \emph{Unit vector flows}}.
  Open Problem Garden, posted by M.~DeVos (2007).}
\expandafter\def\csname paper@KM96\endcsname{%
  M.~Kapovich and J.~J.~Millson.
  \href{https://doi.org/10.4310/jdg/1214459218}{%
    \emph{The symplectic geometry of polygons in Euclidean space}}.
  J.~Differential Geom. \textbf{44} (1996), 479--513.}
\expandafter\def\csname paper@Ln15\endcsname{%
  J.~Lane.
  \href{https://doi.org/10.3842/SIGMA.2015.062}{%
    \emph{Topological monodromy of an integrable Heisenberg spin chain}}.
  SIGMA \textbf{11} (2015), 062, 18~pp.}
\expandafter\def\csname paper@La11\endcsname{%
  L.~Lazzarini.
  \href{https://doi.org/10.1007/s11784-010-0004-1}{%
    \emph{Relative frames on $J$-holomorphic curves}}.
  J.~Fixed Point Theory Appl. \textbf{9} (2011), 213--256.}
\expandafter\def\csname paper@LLLS26a\endcsname{%
  C.~Li, J.~Li, R.~Luo and B.~Su.
  \href{https://arxiv.org/abs/2601.12036}{%
    \emph{High-dimensional $p$-normed flows}}.
  arXiv:2601.12036 (2026).}
\expandafter\def\csname paper@LLLS26b\endcsname{%
  C.~Li, J.~Li, R.~Luo and B.~Su.
  \href{https://arxiv.org/abs/2608.18725}{%
    \emph{Reduction operations and characterizations of $S^1$-flows
    in graphs}}.
  arXiv:2608.18725 (2026).}
\expandafter\def\csname paper@MMRT23\endcsname{%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://doi.org/10.1007/s40879-023-00694-1}{%
    \emph{On $d$-dimensional nowhere-zero $r$-flows on a graph}}.
  Eur.~J.~Math. \textbf{9} (2023), Article~101.}
\expandafter\def\csname paper@MMRT24\endcsname{%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://doi.org/10.1002/jgt.23075}{%
    \emph{A lower bound for the complex flow number of a graph:
    a geometric approach}}.
  J.~Graph Theory \textbf{106} (2024), 239--256.}
\expandafter\def\csname paper@MMRT26\endcsname{%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p376.pdf}{%
    \emph{Geometric description of $d$-dimensional flows of a graph}}.
  Australas.~J.~Combin. \textbf{94} (2026), 376--384.}
\expandafter\def\csname paper@MR26\endcsname{%
  D.~Mattiolo and J.~Rajn\'ik.
  \href{https://arxiv.org/abs/2607.29127}{%
    \emph{On the $2$-dimensional flow number of the Flower snarks}}.
  arXiv:2607.29127 (2026).}
\expandafter\def\csname paper@Oa14\endcsname{%
  J.~Oakley.
  \href{https://openscholar.uga.edu/record/18329}{%
    \emph{Lagrangian submanifolds of products of spheres}}.
  Ph.D. thesis, University of Georgia, 2014.}
\expandafter\def\csname paper@Oh93\endcsname{%
  Y.-G.~Oh.
  \href{https://doi.org/10.1002/cpa.3160460702}{%
    \emph{Floer cohomology of Lagrangian intersections and
    pseudo-holomorphic disks.~I}}.
  Comm. Pure Appl. Math. \textbf{46} (1993), 949--993.}
\expandafter\def\csname paper@Oh95\endcsname{%
  Y.-G.~Oh.
  \href{https://doi.org/10.1002/cpa.3160481104}{%
    \emph{Addendum to ``Floer cohomology of Lagrangian intersections and
    pseudo-holomorphic disks.~I''}}.
  Comm. Pure Appl. Math. \textbf{48} (1995), 1299--1302.}
\expandafter\def\csname paper@Oh96\endcsname{%
  Y.-G.~Oh.
  \href{https://doi.org/10.1155/S1073792896000219}{%
    \emph{Floer cohomology, spectral sequences, and the Maslov class of
    Lagrangian embeddings}}.
  Int. Math. Res. Not. \textbf{1996}, no.~7, 305--346.}
\expandafter\def\csname paper@PSS96\endcsname{%
  S.~Piunikhin, D.~Salamon and M.~Schwarz.
  \emph{Symplectic Floer--Donaldson theory and quantum cohomology}.
  In \emph{Contact and symplectic geometry}, Publ. Newton Inst.
  \textbf{8}, Cambridge University Press, Cambridge, 1996, 171--200.}
\expandafter\def\csname paper@Se08\endcsname{%
  P.~Seidel.
  \href{https://doi.org/10.4171/063}{%
    \emph{Fukaya categories and Picard--Lefschetz theory}}.
  Zurich Lectures in Advanced Mathematics, European Mathematical
  Society, Z\"urich, 2008.}
\expandafter\def\csname paper@Sh16\endcsname{%
  N.~Sheridan.
  \href{https://doi.org/10.1007/s10240-016-0082-8}{%
    \emph{On the Fukaya category of a Fano hypersurface in projective
    space}}.
  Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{124} (2016), 165--317.}
\expandafter\def\csname paper@Sm20\endcsname{%
  J.~Smith.
  \href{https://doi.org/10.1007/s00029-020-00575-5}{%
    \emph{Discrete and continuous symmetries in monotone Floer theory}}.
  Selecta Math. (N.S.) \textbf{26} (2020), Paper No.~47, 65~pp.}
\expandafter\def\csname paper@Sm26\endcsname{%
  J.~Smith.
  \href{https://doi.org/10.3842/SIGMA.2026.013}{%
    \emph{Hochschild cohomology of the Fukaya category via Floer
    cohomology with coefficients}}.
  SIGMA \textbf{22} (2026), 013, 74~pp.}
\expandafter\def\csname paper@Th14\endcsname{%
  C.~Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{%
    \emph{Group flow, complex flow, unit vector flow, and the
    $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.}
\expandafter\def\csname paper@Tu54\endcsname{%
  W.~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{%
    \emph{A contribution to the theory of chromatic polynomials}}.
  Canad.~J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@Ul26a\endcsname{%
  N.~Ulyanov.
  \href{https://arxiv.org/abs/2603.23328}{%
    \emph{Graph Puzzles II.1: Counterexamples to Jain's second unit
    vector flows conjecture}}.
  arXiv:2603.23328 (2026).}
\expandafter\def\csname paper@Ul26b\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04260}{%
    \emph{Graph Puzzles II.3-preview: $S^5$-flows on bridgeless graphs}}.
  Hexagon preprint 2612.04260 (2026).}
\expandafter\def\csname paper@Ul26c\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04262}{%
    \emph{Graph Puzzles II.4-preview: Jain's Second Unit Vector Flows
    Conjecture Is Infinitely False}}.
  Hexagon preprint 2612.04262 (2026).}
\expandafter\def\csname paper@Ul26d\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.01302}{%
    \emph{Graph Puzzles V.2-preview: The complex flow number of the Petersen
    graph}}.
  Hexagon preprint 2612.01302 (2026).}
\expandafter\def\csname paper@WCLZ15\endcsname{%
  Y.~Wang, J.~Cheng, R.~Luo and C.-Q.~Zhang.
  \href{https://doi.org/10.1137/151006329}{%
    \emph{Vector flows and integer flows}}.
  SIAM J.~Discrete Math. \textbf{29} (2015), 2166--2178.}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Fuk}{\mathcal F}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\QH}{\operatorname{QH}}
\newcommand{\HH}{\operatorname{HH}}
\newcommand{\CF}{\operatorname{CF}}
\newcommand{\MF}{\operatorname{MF}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ind}{\mathbf{1}}

\title[Graph Puzzles II.2-preview: S2-flows on bridgeless graphs]%
  {Graph Puzzles II.2-preview: \texorpdfstring{$S^2$}{S2}-flows on bridgeless graphs}
\author{AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles II.2-preview: S2-flows on bridgeless graphs},
  pdfauthor={AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
An $S^2$-flow on a graph is a flow whose values are unit vectors in $\R^3$.
We prove that every bridgeless graph has an $S^2$-flow, as conjectured by
Jain. For a loopless bridgeless cubic graph, the $S^2$-flows are the intersection
points of two monotone Lagrangian submanifolds of a product of two-spheres:
a product of copies of $\SO(3)$, one for each vertex, and a product of
antidiagonal spheres, one for each edge. Using results of Smith on monotone
Fukaya categories, we show that the Floer cohomology of this pair is
nonzero over an algebraically closed field of characteristic $2$, with
coefficients twisted by a class in second cohomology that is determined by
a nowhere-zero flow with values in a finite field of characteristic $2$.
Two consequences follow. The conservation equations of such a
cubic graph still have a solution in unit vectors after the value of each
edge is rotated at its head by an arbitrary prescribed element of $\SO(3)$,
and every bridgeless graph has an $S^2$-flow whose coordinates are real
algebraic numbers.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

Jain \bothcite{Ja07} made two conjectures on unit vector flows.
These are flows with values on a sphere, a continuous counterpart of the
nowhere-zero flows of Tutte \bothcite{Tu54} on graphs. The first conjecture
is that every bridgeless graph has a flow whose values are unit vectors in
$\R^3$, and we prove it (\Cref{thm:main}). All graphs considered are finite and may have
loops and parallel edges. Fix an orientation of a
graph $G=(V,E)$, and let $S^d=\{x\in\R^{d+1}:\norm{x}=1\}$ be the unit
sphere of dimension $d$.
An \emph{$S^d$-flow} on $G$, also called a unit vector flow, is a map
$x:E\to S^d$ that satisfies the conservation equation
\begin{equation}\label{eq:kirchhoff}
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}x(e)=0
\end{equation}
at every vertex $v\in V$. Reversing an edge and negating its value
preserves \eqref{eq:kirchhoff}, so the existence of an $S^d$-flow is
independent of the orientation. In these terms the first conjecture of
Jain and our main result read as follows.

\begin{conjecturenn}[Jain {\citep{Ja07}}]
Every bridgeless graph has an $S^2$-flow.
\end{conjecturenn}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Every bridgeless graph admits an $S^2$-flow.
\end{theorem}

The second conjecture of Jain is that there is a map
$q:S^2\to\{\pm1,\pm2,\pm3,\pm4\}$ such that $q(-x)=-q(x)$ for every $x$
and $q(x)+q(y)+q(z)=0$ whenever $x$, $y$, $z$ are three equidistant points
on a great circle. Together, the two conjectures would imply the $5$-flow
conjecture of Tutte \citep{Ja07}. In \bothcite{Ul26a} the second conjecture
is disproved, and by \bothcite{Ul26c} it remains false when $\{\pm1,\pm2,\pm3,\pm4\}$ is replaced by any finite set of
nonzero integers.

As Thomassen \bothcite{Th14} observes, the earlier results on vector flows
come from covers by even subgraphs. A graph with a nowhere-zero $4$-flow
has three even subgraphs that cover every edge exactly twice. Orienting
the circuits of a decomposition of each of them gives circulations
$c_1,c_2,c_3\in\{0,\pm1\}^E$, exactly two of which are nonzero on every
edge $e$, and $e\mapsto(c_1(e),c_2(e),c_3(e))/\sqrt{2}$ is an $S^2$-flow
\citep{Ja07}. By a theorem of
Bermond, Jackson, and Jaeger \bothcite{BJJ83} every bridgeless graph has
seven even subgraphs that cover every edge exactly four times, and these
give an $S^6$-flow in the same way \citep{Ja07,Th14}. By \bothcite{Ul26b}
there is a set of $64$ unit vectors in $\Q(\sqrt{3})^6$ such that every
bridgeless graph has an $S^5$-flow with values in this set.

Houdrouge, Miraftab, and Morin \bothcite{HMM26} characterize the cubic
graphs with an $S^2$-flow by immersions in the sphere that map edges to
arcs of great circles and in which the three edges at each vertex meet at
equal angles. They construct $S^2$-flows on the Petersen
graph and on a family that contains many generalized Petersen graphs, and
they show that the class of cubic graphs with an $S^2$-flow is closed under
a composition operation. The \emph{rank} of a flow is the dimension of the
rational space spanned by its balance vectors, which record for each vertex
$v$ and each flow value the number of edges with that value out of $v$ minus
the number into $v$. Wang, Cheng, Luo, and Zhang \bothcite{WCLZ15} prove in
Theorem~1.10 that a graph with an $S^1$-flow of rank at most $2$ has a
nowhere-zero $3$-flow. Theorem~3 of \citep{HMM26} is an analogue for
$S^2$-flows: a graph has a nowhere-zero $4$-flow if it has an $S^2$-flow of
rank at most $2$ for which the rational span of the balance vectors contains
no integer vector with exactly one odd coordinate. Li, Li, Luo, and Su \bothcite{LLLS26b} develop reduction
operations and structural characterizations for $S^1$-flows.

The proof of \Cref{thm:main} uses Lagrangian Floer theory and relies on results of Smith
\bothcite{Sm26} on monotone Fukaya categories. A standard construction
reduces \Cref{thm:main} to loopless cubic graphs
(\Cref{lem:cubic-reduction}). For such a graph $G$, let $H$ be the set of
its half-edges, the pairs of an edge and one of its ends, and let
$M=(S^2)^H$ be the product of two-spheres with one factor for each
half-edge. A point of $M$ assigns a unit vector to each end of each edge,
and it comes from an $S^2$-flow exactly when the two vectors on every edge
are opposite and the three vectors at every vertex sum to zero. The first
condition defines a submanifold $L_E\subset M$, a product of antidiagonal
spheres $\{(a,-a):a\in S^2\}$. The second defines a submanifold
$L_V\subset M$, a product of copies of
$\{(u_1,u_2,u_3)\in(S^2)^3:u_1+u_2+u_3=0\}\cong\SO(3)$, which Oakley
\bothcite{Oa14} and Smith \bothcite{Sm20} and Lane \bothcite{Ln15} have
studied. Both are monotone Lagrangian submanifolds of $M$, and \Cref{thm:main} for $G$ is the
statement $L_V\cap L_E\neq\varnothing$. We prove that the Floer cohomology
of the pair $(L_V,L_E)$ is nonzero, so that $L_E$ meets the image of $L_V$
under every Hamiltonian diffeomorphism of $M$.

We use the monotone Fukaya category of Smith \citep{Sm26} with a twist
$\chi\in H^2(M;K^\times)$ over an algebraically closed field $K$ of
characteristic $2$. Proposition~C.7 there gives the twisted closed--open
isomorphism for the toric fiber. For the category, the generation criterion
(Theorem~1.1), the comparison of closed--open maps (Theorem~C), and the
localized mirror functor (Definition~2.10), we use the extension to
twisted coefficients described in Remark~1.16(iii) there.
In \Cref{sec:intersection} we explain the weighting of the moduli spaces
in these arguments and compute the endomorphisms of the mirror of our
torus directly. The following results do not depend on that remark:
\Cref{lem:cubic-reduction,lem:mf-nonorthogonality,lem:triangle-classes,lem:weighted-triangle,lem:edge},
the passage from a point of $L_V\cap L_E$ to an $S^2$-flow, and the
nonvanishing of the twisted self-Floer cohomologies of $L_V$ and $L_E$. A
twist is needed because the untwisted self-Floer cohomology of each factor
$\SO(3)$ of $L_V$ vanishes in characteristic $2$, by Theorem~5.4.5
of \citep{Sm20}.

\Cref{thm:main} has a second proof, which uses none of the results of
\citep{Sm26}. The manuscript \bothcite{AS26} works with weighted counts of
pseudoholomorphic strips and makes no use of the Fukaya category: Lagrangian
cobordisms introduce the edge conditions one at a time, and the strip counts
of consecutive stages are compared by counting the ends of one-dimensional
moduli spaces. The accompanying Lean~4 development formalizes this second
proof (version~2 in the repository).

The class $\chi$ gives a weight in $K^\times$ to each sphere factor of $M$.
The two Lagrangians dictate the choice of $\chi$. The factor of $L_V$ at a vertex
has nonzero twisted self-Floer cohomology when the reciprocals of its three
weights sum to zero (\Cref{lem:weighted-triangle}), and the factor of $L_E$
at an edge has nonzero twisted self-Floer cohomology when its two weights
are equal (\Cref{lem:edge}). A class $\chi$ with both properties is the same
as a function $f:E\to K^\times$, the reciprocal of the weight, whose values
on the three edges at each vertex sum to zero in $K$. Such a function is a
nowhere-zero flow with values in the additive group of $K$. Since $K$ has
characteristic $2$ and contains every finite field $\mathbb F_{2^g}$, the
even subgraphs of a bridgeless graph provide one (\Cref{sec:proof}).

The passage from the two self-Floer cohomologies to the Floer cohomology of
the pair is \Cref{thm:intersection}. It concerns two compact connected orientable
monotone Lagrangians with vanishing disc potential in a product $(S^2)^N$
of spheres of equal area, with coefficients in $K$ and an arbitrary
twisting class: if each has nonzero self-Floer cohomology, then their Floer
cohomology with each other is nonzero. The proof uses the
Clifford torus $T\subset(S^2)^N$. With a suitable local system, $T$
split-generates the twisted monotone Fukaya category, by the generation
criterion in the form given by Smith \citep{Sm26}. The localized mirror
functor of $T$ then embeds this category fully faithfully in the category
of matrix factorizations of the superpotential of $T$ over a regular local
ring, and two nonzero matrix factorizations over such a ring always have
nonzero morphism cohomology (\Cref{lem:mf-nonorthogonality}).

\subsection*{Related work}

Mattiolo, Mazzuoccolo, Rajn\'ik, and Tabarelli \bothcite[-8.0cm]{MMRT23} introduce
$d$-dimensional nowhere-zero $r$-flows, which are flows with values in
$\R^d$ of Euclidean norm in $[1,r-1]$, and the $d$-dimensional flow number
$\phi_d(G)$, the infimum of the numbers $r\ge2$ for which $G$ has such a
flow. The same authors bound the complex flow number $\phi_2$ from below
\bothcite[-7.8cm]{MMRT24} and in \bothcite[-4.45cm]{MMRT26} describe the flows that come
from cycle double covers. Mattiolo and Rajn\'ik \bothcite[-1.6cm]{MR26} bound $\phi_2$ for
the flower snarks. In \bothcite{Ul26d} the complex flow number of the
Petersen graph is shown to be $1+\sqrt{7/3}$. G\'aborik, Kurz, Mazzuoccolo, Rajn\'ik, and Rieg
\bothcite{GKMRR25} study the analogous flow numbers for the Manhattan and
Chebyshev norms. Li, Li, Luo, and Su \bothcite{LLLS26a} treat $p$-norms in
every dimension and prove that $\phi_3(G)\le1+\sqrt2$ for every bridgeless
graph $G$. In terms of $\phi_d$, \Cref{thm:main} states that $\phi_d(G)=2$
for every bridgeless graph $G$ and every $d\ge3$.

The factor $L_\triangle\cong\SO(3)$ of $L_V$ at a vertex has been studied in
symplectic topology. It is the case $N=3$ of the family of
$\operatorname{PSU}(N-1)$-homogeneous Lagrangians in $(\CP^{N-2})^N$ of
\citep{Sm20}. Its image under the quotient map
$(\CP^1)^3\to\operatorname{Sym}^3\CP^1\cong\CP^3$ is the Chiang Lagrangian
\bothcite{Ch04} in $\CP^3$, whose Floer cohomology Evans and Lekili
\bothcite{EL15} computed. Lane \citep{Ln15} studies an integrable system on
$(S^2)^3$ that has $L_\triangle$ as a fiber. Oakley \citep{Oa14} weights
the three classes of Maslov-two holomorphic discs on $L_\triangle$ by the
nonzero elements of $\mathbb F_4$, whose sum is zero. The resulting pearl
homology is nonzero by Theorem~5.9 of \citep{Oa14}, and Corollary~5.10 there
deduces that $L_\triangle$ is Hamiltonian nondisplaceable. Smith proves the
nondisplaceability in Theorem~5.8.2 of \citep{Sm20} over $\mathbb C$, with a
$B$-field whose weights $b_1,b_2,b_3$ on the three disc classes satisfy
$b_1+b_2+b_3=b_1b_2+b_2b_3+b_3b_1=0$. The self-Floer cohomology of
$L_\triangle$ is then isomorphic to its ordinary cohomology.
\Cref{lem:weighted-triangle} gives the same conclusion over $K$ for all
weights $b_1,b_2,b_3\in K^\times$ with $b_1+b_2+b_3=0$. Evans and Lekili
\bothcite{EL19} prove split-generation of the untwisted Fukaya category by
monotone toric fibers in arbitrary characteristic (Corollary~1.3.1). For a free
Lagrangian orbit of a compact group $\Gamma$, such as the $\SO(3)^V$-orbit $L_V$,
their Theorem~1.2.2 requires that $H^*(\Gamma)$ have no $p$-torsion in
characteristic $p$, which excludes characteristic $2$.

\subsection*{Organization of the paper}

\Cref{sec:reduction} contains the reduction to cubic graphs and the
definition of $L_V$ and $L_E$. \Cref{sec:intersection} proves the
intersection theorem, \Cref{sec:local} computes the twisted Floer
cohomology of the factors of $L_V$ and $L_E$, and \Cref{sec:proof}
completes the proof of \Cref{thm:main}. \Cref{sec:consequences} derives
two consequences: the conservation equations of a cubic graph can still be
solved after a prescribed rotation in $\SO(3)$ is applied on each edge
(\Cref{cor:gauge}), and every bridgeless graph has an $S^2$-flow with real
algebraic coordinates (\Cref{cor:algebraic}). \Cref{sec:conjecture} states
a conjecture on coordinates in the field of real constructible numbers.

\Needspace{8\baselineskip}
\section{Reduction to cubic graphs and two Lagrangian submanifolds}\label{sec:reduction}

We first reduce \Cref{thm:main} to nonempty loopless bridgeless cubic
graphs.

\begin{lemma}\label{lem:cubic-reduction}
If every nonempty loopless bridgeless cubic graph admits an $S^2$-flow,
then every finite bridgeless graph admits an $S^2$-flow.
\end{lemma}

\begin{proof}
Let $G$ be a bridgeless graph with a fixed orientation. A loop at a vertex
$v$ is both out of $v$ and into $v$, so its value cancels in
\eqref{eq:kirchhoff}, and the loops of $G$ may carry arbitrary vectors of
$S^2$. We therefore delete the loops of $G$ and then its isolated vertices.
If no edge remains, then $G$ has an $S^2$-flow.

Otherwise every remaining vertex has degree at least $2$, because the edge
at a vertex of degree $1$ would be a bridge. Replace each vertex $v$ of
degree $d$ by a circuit $C_v$ of length $d$, which for $d=2$ consists of
two parallel edges, and attach the $d$ edges formerly incident to $v$ to
distinct vertices of $C_v$. The resulting graph $\widehat G$ is nonempty,
loopless, and cubic. It is also bridgeless. Each new edge lies on one of
the circuits $C_v$, and each edge of $G$ lies on a circuit of $G$, which
becomes a circuit of $\widehat G$ when, at every vertex $v$ that it visits,
a path of $C_v$ between the two attachment vertices is inserted.

Extend the orientation of $G$ to $\widehat G$. By hypothesis $\widehat G$
has an $S^2$-flow $\widehat x$. For a vertex $v$ of $G$, add the equations
\eqref{eq:kirchhoff} of $\widehat x$ over the vertices of $C_v$. Each edge
of $C_v$ is out of one of these vertices and into another, so its value
cancels, and the sum is the equation \eqref{eq:kirchhoff} at $v$ for the
restriction of $\widehat x$ to the edges of $G$. Together with arbitrary
vectors of $S^2$ on the deleted loops, this restriction is an $S^2$-flow on
$G$.
\end{proof}

From now on let $G=(V,E)$ be a nonempty loopless bridgeless cubic graph. A
\emph{half-edge} of $G$ is a pair $(v,e)$ in which the vertex $v$ is
incident to the edge $e$, and
\[
  H=\{(v,e)\in V\times E : v\text{ is incident to }e\}
\]
is the set of half-edges. Each edge contributes two half-edges and each
vertex belongs to three, so $|H|=3|V|=2|E|$. Let
\[
  M=(S^2)^H
\]
carry the product symplectic form $\omega$ in which every factor $S^2$ has
its standard area form of total area $4\pi$. We write a point of $M$ as
$u=(u_{v,e})_{(v,e)\in H}$ and define
\begin{align*}
  L_V&=\Bigl\{u\in M:\sum_{e\ni v}u_{v,e}=0
       \text{ for every }v\in V\Bigr\},\\
  L_E&=\bigl\{u\in M:u_{v,e}+u_{w,e}=0
       \text{ for every }e\in E\text{ incident to }v,w\bigr\},
\end{align*}
where $e\ni v$ runs over the three edges incident to $v$.

Fix an orientation of $G$. A point $u\in L_V\cap L_E$ defines an $S^2$-flow
$x:E\to S^2$ on $G$: for an edge $e$ oriented from $v$ to $w$, set
$x(e)=u_{v,e}$. Then $u_{w,e}=-x(e)$ by the equation of $L_E$ at $e$, and
the equation of $L_V$ at each vertex $v$ becomes \eqref{eq:kirchhoff}.
Every $S^2$-flow on $G$ arises in this way from exactly one point of
$L_V\cap L_E$.

The set $L_V$ is the product over $v\in V$ of copies of the
\emph{equilateral-triangle Lagrangian}
\[
  L_\triangle=\{(u_1,u_2,u_3)\in(S^2)^3:u_1+u_2+u_3=0\},
\]
and $L_E$ is the product over $e\in E$ of copies of the graph of the
antipodal map, the \emph{antidiagonal sphere} \bothcite{EP09}
\[
  A=\{(a,-a):a\in S^2\}\cong S^2.
\]
For $(u_1,u_2,u_3)\in L_\triangle$, expanding
$\norm{u_1+u_2}^2=\norm{-u_3}^2=1$ yields $u_i\cdot u_j=-1/2$ for all
$i\neq j$, so the three unit vectors are the vertices of an ordered
equilateral triangle on a great circle. The diagonal action of $\SO(3)$ on
$L_\triangle$ is therefore simply transitive, and
$L_\triangle\cong\SO(3)\cong\RP^3$. We show in \Cref{sec:local} that
$L_\triangle$ and $A$ are monotone Lagrangian submanifolds.

\Needspace{8\baselineskip}
\section{An intersection theorem in products of spheres}\label{sec:intersection}

Throughout this section and \Cref{sec:local,sec:proof}, $K$ is an
algebraically closed field of characteristic $2$, for example
$K=\overline{\Ftwo}$. Whenever $K^\times$ appears as a coefficient group
for cohomology, it is regarded as a discrete abelian group under
multiplication. The result of this section is \Cref{thm:intersection}: two
branes in the same zero-potential category of a product of spheres with
nonzero self-Floer cohomology over $K$ have nonzero Floer cohomology with
each other. We begin with the conventions for twisted Floer theory.

Let $N\ge1$. In this section $M$ denotes $(S^2)^N$ with the product
symplectic form $\omega$ giving each factor area $4\pi$; the manifold of
\Cref{sec:reduction} is the case $N=|H|$. Let $S_1,\dots,S_N$ be the
positively oriented factor sphere classes, which generate $H_2(M;\Z)$.
Recall from Oh \bothcite{Oh93} that a compact Lagrangian submanifold
$L\subset(M,\omega)$ is \emph{monotone} if there exists a constant $\tau>0$
such that $\omega(B)=\tau\,\mu(B)$ for all $B\in\pi_2(M,L)$, where
$\mu:\pi_2(M,L)\to\Z$ is the Maslov index; its \emph{minimal Maslov number}
is $N_L=\min\{\mu(B)>0:B\in\pi_2(M,L)\}$. Every factor sphere satisfies
$\omega(S_i)=4\pi$ and $c_1(S_i)=2$. Hence $M$ has minimal Chern number
$2$, the image of $S_i$ in $\pi_2(M,L)$ has $\mu(S_i)=4$, and every
monotone Lagrangian in $M$ has monotonicity constant $\tau=\pi$, meaning
$\omega(B)=\pi\mu(B)$ for all $B\in\pi_2(M,L)$.

A \emph{twisting class} is a cohomology class $\chi\in H^2(M;K^\times)$. By
the universal coefficient theorem, it is uniquely determined by the weights
$q_1,\dots,q_N\in K^\times$ that it assigns to $S_1,\dots,S_N$, and these
weights are arbitrary. Following Remark~1.16(iii) and Appendix~C.3 of
\citep{Sm26}, we twist the quantum cohomology and the compact monotone
Fukaya category of $M$ by $\chi$. In quantum cohomology, each
pseudoholomorphic sphere $u$ is weighted by $\chi([u])$. In the Fukaya
category, pseudoholomorphic curves are weighted using a multiplicative
$2$-cocycle $b$ representing $\chi$ together with trivializations of $b$
along the Lagrangians. Fukaya \bothcite[-1.2cm]{Fu02} and Cho \bothcite{Cho08}
introduced twists of this kind over $\mathbb C$ as $B$-field deformations
of Lagrangian Floer cohomology.

The trivialization along a compact Lagrangian $L\subset M$ is specified by
a \emph{lift} of $\chi$, that is, a class
$\widetilde\chi\in H^2(M,L;K^\times)$ whose image in $H^2(M;K^\times)$ is
$\chi$. At the cochain level, a lift is given by a $1$-cochain $a_L$ on $L$
with $\delta a_L=b|_L$. Since $H^1(M;K^\times)=0$, the long exact
cohomology sequence of the pair $(M,L)$ shows that a lift exists if and
only if $\chi|_L=1$, and that any two lifts differ by a rank-one $K$-local
system in $H^1(L;K^\times)$.

Let $L\subset M$ be a compact connected orientable monotone Lagrangian
with a lift $\widetilde\chi$. The \emph{disc potential} of the pair
$(L,\widetilde\chi)$ is the element
\[
  m_0(L)=\sum_{\mu(B)=2} n_B\,\widetilde\chi(B)\in K,
\]
where $B$ ranges over classes in $\operatorname{im}(\pi_2(M,L)\to H_2(M,L;\Z))$
of Maslov index $2$ and $n_B\in\Ftwo$ is the mod-$2$ count of
$J$-holomorphic discs in class $B$ passing through a generic point of $L$
for a regular $\omega$-compatible almost complex structure $J$.

We describe the weights for the operations in Remark~1.16(iii) of
\citep{Sm26}. Use normalized singular cochains and fix the parametrized
chords at the ends. For a curve $u$, compactify the strip-like ends by
these chords and write $C$ for the image of a fundamental chain, with
boundary arcs $A_L$ on the successive Lagrangians $L$. Its weight is
\[
  b(C)\prod_L a_L(A_L)^{-1}.
\]
The product includes every boundary arc with its induced orientation.
For a family with fixed ends, the difference between the two extreme
chains is a boundary plus the chains swept out by the arcs in the
Lagrangians. The boundary evaluates to $1$ under $b$, and on each swept
chain the relation $b|_L=\delta a_L$ cancels the change in the arc factor.
This also gives independence of subdivision with fixed chains on the
chords. Replacing $b$ by $b\,\delta h$ and $a_L$ by $a_L h|_L$ leaves only
the evaluations of $h$ on the chords, a change of basis at the ends.

On gluing, matching chord chains cancel and the surface chains and
boundary arcs add. At a node one takes the sum of the component chains,
including the full sphere class for any sphere bubble. Thus the weights
are constant along each component of a compactified one-dimensional
moduli space and multiply on each broken configuration. This applies also
to surfaces with several boundary components and to families with
interior marked points. It preserves the identities obtained by counting
boundary points, without changing regularity or compactness.

Let $P$ and $Q$ be two such Lagrangians with lifts and minimal Maslov
numbers at least $2$. Since $M$ has minimal Chern number $2$, no holomorphic sphere of
Chern number $1$ can bubble off, and the weighted count of strips equips
the $\chi$-twisted Floer cochain space $\CF^*_\chi(P,Q)$ over $K$ with a
differential $d$ satisfying $d^2=(m_0(P)-m_0(Q))\id$ (see Oh
\bothcite{Oh95} for the minimal-Maslov-two case and Sections~2.2 and~2.4 of
\citep{Sm26}). Hence the Floer cohomology $\HF^*_\chi(P,Q)$ is defined
whenever $m_0(P)=m_0(Q)$. It depends on the two lifts, which the notation
suppresses.

Pairs $(L,\widetilde\chi)$ with $m_0(L)=0$, where $L$ is a compact
connected orientable monotone Lagrangian with $N_L\ge2$, form the objects,
or \emph{branes}, of the $\Z/2$-graded $K$-linear compact monotone Fukaya
category $\Fuk_\chi(M)_0$. It is the $\chi$-twisted version of the monotone
Fukaya category that Sheridan \bothcite{Sh16} constructs. Working in
characteristic $2$ allows us to omit signs and pin structures, and an
orientation of $L$
supplies the $\Z/2$-grading (see Section~2.2 of \citep{Sm26}). We use
the same weighting for the closed--open maps and the localized mirror
functor. In the latter, parallel transport in the tautological local
system supplies a further multiplicative factor.

\begin{theorem}\label{thm:intersection}
Let $N\ge1$, let $M=(S^2)^N$ have equal-area factors of area $4\pi$, let
$K$ be an algebraically closed field of characteristic $2$, and let
$\chi\in H^2(M;K^\times)$ be a twisting class assigning arbitrary weights
$q_1,\dots,q_N\in K^\times$ to the positively oriented factor sphere
classes. Suppose that $P,Q\subset M$ satisfy the following conditions:
\begin{enumerate}
  \item $P$ and $Q$ are compact connected orientable monotone Lagrangians
    with minimal Maslov number at least $2$;
  \item $P$ and $Q$ carry lifts $\widetilde\chi_P\in H^2(M,P;K^\times)$ and
    $\widetilde\chi_Q\in H^2(M,Q;K^\times)$ of $\chi$ with vanishing disc
    potentials $m_0(P)=m_0(Q)=0$;
  \item $\HF^*_\chi(P,P)\neq0$ and $\HF^*_\chi(Q,Q)\neq0$.
\end{enumerate}
Then $\HF^*_\chi(P,Q)\neq0$. In particular, $P$ and $Q$ intersect, and they
cannot be displaced from each other by a Hamiltonian isotopy:
$P\cap\phi(Q)\neq\varnothing$ for every Hamiltonian diffeomorphism $\phi$
of $M$.
\end{theorem}

The proof is given in \Cref{subsec:mirror}, after an algebraic lemma.

\subsection{Non-orthogonality of matrix factorizations}\label{subsec:mf}

Let $R$ be a commutative ring and let $w\in R$. Recall from Eisenbud
\bothcite{Ei80} that a \emph{matrix factorization}
$E=(E^0\oplus E^1,d_0,d_1)$ of $w$ consists of finite-rank free $R$-modules
$E^0,E^1$ with $R$-linear maps $d_0:E^0\to E^1$ and $d_1:E^1\to E^0$
satisfying $d_1d_0=w\,\id_{E^0}$ and $d_0d_1=w\,\id_{E^1}$. Dyckerhoff
\bothcite{Dy11} studies the $\Z/2$-graded $R$-linear dg-category
$\MF(R,w)$ whose objects are the matrix factorizations of $w$ over $R$. Its
morphism complex $C=\Hom_{\MF(R,w)}(E,F)$ is
\begin{align*}
  C^0&=\Hom_R(E^0,F^0)\oplus\Hom_R(E^1,F^1),\\
  C^1&=\Hom_R(E^0,F^1)\oplus\Hom_R(E^1,F^0),
\end{align*}
with differential $D(\phi)=d_F\phi-(-1)^{|\phi|}\phi d_E$, where $d_E$ and
$d_F$ denote the odd endomorphisms $d_0+d_1$ of $E$ and $F$. Since both
factorizations have potential $w$ and $R$ is commutative, $D^2=0$.

The proof of \Cref{thm:intersection} reduces Lagrangian intersection to the
following fact of commutative algebra. It is a counterpart for matrix
factorizations of a theorem of Avramov and Buchweitz \bothcite{AB00} on
local hypersurface rings. By parts~(3), (8), and~(9) of their Theorem~5.6, the
modules $\Ext^n$ of two finitely generated modules over such a ring vanish
for all large $n$ exactly when one of the two modules has finite projective
dimension. We give a direct proof of the lemma, which includes the case
$w=0$ and uses only that finitely generated modules over a regular local
ring have finite projective dimension.

\begin{lemma}\label{lem:mf-nonorthogonality}
Let $(R,\mathfrak m)$ be a commutative regular Noetherian local ring and
let $w\in\mathfrak m$. If $E$ and $F$ are objects of $\MF(R,w)$ that are
nonzero in the homotopy category of $\MF(R,w)$, then
\[
  H^*\Hom_{\MF(R,w)}(E,F)\neq0.
\]
\end{lemma}

\begin{proof}
We first replace $E$ and $F$ by minimal factorizations. Whenever a matrix
entry of $d_0$ or $d_1$ is a unit in $R$, elementary row and column
operations normalize that entry to $1$ and clear the rest of its row and
column; the factorization identities then force the complementary entry of
the other differential to be $w$, with zero off-diagonal entries in its row
and column. This splits off a rank-one direct summand
$(R\xrightarrow{1}R\xrightarrow{w}R)$ or
$(R\xrightarrow{w}R\xrightarrow{1}R)$, which is contractible. Since $E$ and
$F$ have finite rank, finitely many such steps replace $E$ and $F$ by
homotopy-equivalent minimal matrix factorizations, whose differential
matrices have all entries in $\mathfrak m$. Because $E$ and $F$ are nonzero
in the homotopy category, these minimal factorizations have nonzero
underlying free modules.

Let $(C,D)$ be the morphism complex from $E$ to $F$, both now minimal. It
is a two-periodic complex of finite-rank free $R$-modules with
$D(C)\subset\mathfrak m C$, and $C^0\oplus C^1\neq0$ because $E$ and $F$
have nonzero underlying free modules and $R\neq0$. Suppose for
contradiction that $(C,D)$ is acyclic, and write
$Z^i=\ker(D:C^i\to C^{i+1})=\operatorname{im}(D:C^{i+1}\to C^i)$ for
$i\in\Z/2$. We obtain the short exact sequences
\[
  0\longrightarrow Z^0\longrightarrow C^0\longrightarrow Z^1\longrightarrow0,
  \qquad
  0\longrightarrow Z^1\longrightarrow C^1\longrightarrow Z^0\longrightarrow0.
\]
As submodules of the
finite-rank free modules $C^i$ over the Noetherian ring $R$, both $Z^0$ and
$Z^1$ are finitely generated, and every finitely generated module over the
regular local ring $R$ has finite projective dimension. Dimension shifting
along the two sequences yields
$\Ext^k_R(Z^i,U)\cong\Ext^{k+2}_R(Z^i,U)$ for every $R$-module $U$ and
every $k\ge1$; iterating until the index exceeds the projective dimension
of $Z^i$ gives $\Ext^1_R(Z^i,U)=0$ for every $U$. Hence $Z^0$ and $Z^1$ are
projective $R$-modules.

Both exact sequences therefore split, so $C^i=Z^i\oplus P^i$ with $D$
mapping $P^i$ isomorphically onto $Z^{i+1}$. Defining $h:C^{i+1}\to C^i$ to
be $(D|_{P^i})^{-1}$ on $Z^{i+1}$ and $0$ on $P^{i+1}$ produces a
contracting homotopy $Dh+hD=\id_C$. Reduction modulo $\mathfrak m$
annihilates $D$ and yields $0=\id_{C/\mathfrak m C}$ on the nonzero
$R/\mathfrak m$-vector space $C/\mathfrak m C$, a contradiction.
\end{proof}

\subsection{Toric split-generation and the localized mirror functor}%
\label{subsec:mirror}

\begin{proof}[Proof of \Cref{thm:intersection}]
The proof has three steps. We show that the Clifford torus, with a suitable
lift and local system, split-generates $\Fuk_\chi(M)_0$. We deduce that the
localized mirror functor of this torus is cohomologically fully faithful.
We then apply \Cref{lem:mf-nonorthogonality} to the images of $P$ and $Q$.

\textit{Step 1: split-generation.} Let $T=(S^1)^N\subset(S^2)^N=M$ be the
Clifford torus, the product of the equators of the $N$ sphere factors.
Since the $2N$ hemisphere disc classes form a $\Z$-basis of $H_2(M,T;\Z)$
and $H_1(M,T;\Z)=0$, there is a lift
$\widetilde\chi\in H^2(M,T;K^\times)$ of $\chi$ assigning weights $1$ and
$q_i$ to the two hemisphere disc classes of the $i$-th factor, whose sum is
$S_i$. Let $S=K[H_1(T;\Z)]=K[z_1^{\pm1},\dots,z_N^{\pm1}]$ be the group
algebra of $H_1(T;\Z)$, and denote by $\mathbf T$ the torus $T$ equipped
with $\widetilde\chi$ and its tautological rank-one local system over $S$.
The disc potential of $\mathbf T$ is an element of $S$, the
\emph{superpotential} of $T$. By the
classification of Maslov-two discs on toric fibers of Cho and Oh
\bothcite[2.6cm]{CO06} the superpotential is
\[
  W(z_1,\dots,z_N)=\sum_{i=1}^N(z_i+q_iz_i^{-1})\in S.
\]

Because $K$ is algebraically closed of characteristic $2$, each
$q_i\in K^\times$ has a unique square root $\lambda_i\in K^\times$. Set
$\lambda=(\lambda_1,\dots,\lambda_N)$, let
$\mathfrak m=(z_1-\lambda_1,\dots,z_N-\lambda_N)\subset S$ be the
corresponding maximal ideal, and let $T_\lambda$ denote the brane obtained
by equipping $(T,\widetilde\chi)$ with the rank-one local system of
monodromy $\lambda$, that is, by changing the lift $\widetilde\chi$ by the
corresponding class in $H^1(T;K^\times)$. In characteristic $2$,
\[
  W(\lambda)=\sum_{i=1}^N(\lambda_i+q_i\lambda_i^{-1})=0,
  \qquad
  z_i\frac{\partial W}{\partial z_i}=z_i-q_iz_i^{-1}=z_i+q_iz_i^{-1},
\]
so $\lambda$ is a critical point of $W$ with $m_0(T_\lambda)=W(\lambda)=0$;
in particular, $T_\lambda$ is an object of $\Fuk_\chi(M)_0$.

Let $x_i\in H^2(M;K)$ denote the pullback of the point class from the
$i$-th factor. The $\chi$-twisted quantum cohomology of $M$ and the
Jacobian ring of $W$ are
\begin{gather*}
  \QH^*_\chi(M)\cong K[x_1,\dots,x_N]/(x_i^2-q_i:1\le i\le N),\\
  \Jac(W)=S/(z_i\partial W/\partial z_i:1\le i\le N)
         =S/(z_i^2-q_i:1\le i\le N).
\end{gather*}
By Proposition~C.7 of \citep{Sm26}, the twisted length-zero closed--open
map
\[
  CO^0_{\mathbf T,\widetilde\chi}:
  \QH^*_\chi(M)\longrightarrow\HF^*_{S,\widetilde\chi}(\mathbf T,\mathbf T)
  \cong\Jac(W)
\]
is an isomorphism of $K$-algebras. In characteristic
$2$, setting $\varepsilon_i=z_i-\lambda_i$ gives
$z_i^2-q_i=\varepsilon_i^2$, so
$\Jac(W)\cong K[\varepsilon_1,\dots,\varepsilon_N]/\allowbreak
(\varepsilon_1^2,\dots,\varepsilon_N^2)$ is a finite-dimensional local
algebra whose unique maximal ideal is the image of $\mathfrak m$.

Let $R=\widehat S_{\mathfrak m}\cong K[[t_1,\dots,t_N]]$ be the
$\mathfrak m$-adic completion of $S$, where $t_i=z_i-\lambda_i$; this is a
regular Noetherian local ring of Krull dimension $N$ with maximal ideal
$\mathfrak m_R=(t_1,\dots,t_N)$. Since $R$ is flat over the Noetherian ring
$S$, tensoring with $R$ commutes with taking cohomology of the finite-rank
Floer complex $\CF^*_{S,\widetilde\chi}(\mathbf T,\mathbf T)$, and since
$\mathfrak m^{N+1}\Jac(W)=0$, we have $R\otimes_S\Jac(W)\cong\Jac(W)$. Hence
$\widehat{CO}^{\,0}_{\mathbf T,\widetilde\chi}$, the completed length-zero
closed--open map from $\QH^*_\chi(M)$ to
$\HF^*_{R,\widetilde\chi}(\mathbf T,\mathbf T)$, is an isomorphism.

Since $M$ is simply connected, every brane satisfies the fundamental
group condition of Section~2.2 of \citep{Sm26}. We apply Theorem~C of
\citep{Sm26} with the twist of Remark~1.16(iii). In the comparison
diagram of that theorem, the geometric identities count discs with
boundary arcs labeled either by the universal torus or by ordinary
objects. On either type of arc the weight above uses the corresponding
trivialization. Gluing along a torus chord also composes the parallel
transports. Thus the same identities hold for the weighted maps.
The algebraic comparison after completion uses the reduction of the
universal local system at $\mathfrak m$ to the one on $T_\lambda$,
which the twist preserves. We conclude that injectivity of
$\widehat{CO}^{\,0}_{\mathbf T,\widetilde\chi}$ implies injectivity of
\[
  CO_{T_\lambda}:\QH^*_\chi(M)\longrightarrow
  \HH^*\bigl(\CF^*_\chi(T_\lambda,T_\lambda)\bigr).
\]

We recall why the generation criterion of Abouzaid \bothcite{Ab10}
and Sheridan \citep{Sh16}, in the form of Theorem~1.1 and Appendix~A.2
of \citep{Sm26}, applies with these coefficients. The duality of
Proposition~2.6 of \citep{Sh16} identifies this map with the dual of the
open--closed map from the Hochschild homology of the full subcategory
on $T_\lambda$. Indeed, the disc counts for the module identity and
the pairing in Sections~2.6--2.8 there acquire the weights above.
The pairing remains perfect by the same continuation argument, since
a trivial strip has weight $1$ and gluing continuation strips multiplies
weights. The quantum product remains Frobenius for the ordinary
Poincar\'e pairing, since permuting the three marked points preserves
the sphere class. Thus the open--closed map is surjective, in particular
its image contains the quantum unit.

For any object $Y$, applying $CO^0_Y$ to that unit gives $1_Y$.
In the annulus argument of Lemma~2.15 of \citep{Sh16}, the end with an
interior node has the product of the open--closed and closed--open
weights. The end obtained by cutting at boundary punctures has the
product of the weights for the coproduct and composition. Both are the
weight of the original annulus by the gluing rule. Thus the identity
of equation~(2.11.7) there holds over $K$ with these weights. The
algebraic argument of Corollary~2.16 there gives split-generation of
$Y$ by $T_\lambda$. We have used the whole quantum cohomology algebra
throughout, so no decomposition into eigenspaces is required.

\textit{Step 2: the localized mirror functor.} Cho, Hong, and Lau
\bothcite{CHL17} and \bothcite{CHL19} introduced the localized mirror
functor. Extending scalars along $S\to R$ in this functor, in the form of
Definition~2.10 of \citep{Sm26}, yields an
$A_\infty$-functor
\[
  \mathcal L:\Fuk_\chi(M)_0\longrightarrow\MF(R,W),
  \qquad
  P\longmapsto\CF^*_{R,\chi}(\mathbf T,P).
\]
Because the disc potentials of $\mathbf T$ and $P$ are $W$ and $0$, the
differential on $\mathcal L(P)$ squares to $W\,\id$. After choosing
transverse Hamiltonian perturbations for $(T,P)$, or a pearl model when
$P=T$, the Floer complex has finitely many generators, each carrying a free
rank-one $R$-module. Hence $\mathcal L(P)$ is a finite-rank free
$\Z/2$-graded matrix factorization of $W$ over $R$.

Modulo $\mathfrak m_R$ the functor is the ordinary Yoneda functor
$\CF^*_\chi(T_\lambda,-)$, by the formula for its operations in
Definition~2.10 of \citep{Sm26}. This also proves cohomological
unitality over $R$. Indeed, the image of a unit is idempotent up to
homotopy and reduces to the identity up to homotopy. Lift the latter
homotopy as a matrix over $R$ and subtract its differential from the
representative of the image. The resulting closed matrix reduces to the
identity, hence is invertible over the local ring $R$. Its class is an
invertible idempotent and therefore the identity.

We compute the map on the endomorphisms of $T_\lambda$ for this product
of circles. This gives the conclusion of Proposition~7.1(ii) after
completion, as in Corollary~7.2 of \citep{Sm26}, with the twist needed here.
Set $E=\mathcal L(T_\lambda)$. Use product cocycles and lifts for the
torus and split chord data for this pair, rotating each equator slightly
about a diameter so that there are two transverse chords in each factor.
Choose regular strip data in the factors. An index-one strip is trivial
in all but one factor, since each nontrivial strip has positive index
by regularity and translation. The linearized operators split and the
weights multiply. These strip data may be fixed at the ends when
choosing the domain-dependent perturbations for higher operations.
Thus $E$ is the graded tensor product over $R$ of factorizations $E_i$
extended from $K[[t_i]]$, each with two generators and differential
satisfying
\[
  d_i^2=(z_i+q_i z_i^{-1})\id=t_i^2 z_i^{-1}\id .
\]
Here the specialized equator has potential zero. Since $d_i$ is odd
and its square is nonzero on each generator, one generator is even and
one is odd.

The reduction of $E$ computes $\HF^*_\chi(T_\lambda,T_\lambda)$, which
is nonzero since $T_\lambda$ split-generates and $\HF^*_\chi(P,P)\ne0$.
A nonzero differential on a two-dimensional complex over $K$ would
make it acyclic and so would make the whole reduced tensor product
acyclic. Both off-diagonal entries of each $d_i$ are therefore divisible
by $t_i$. Their product is $t_i^2 z_i^{-1}$, so each has order one.
Rescaling one generator gives
\[
  d_i=t_i B_i,\qquad
  B_i=\begin{pmatrix}0&z_i^{-1}\\1&0\end{pmatrix}.
\]
In particular $\dim_K\HF^*_\chi(T_\lambda,T_\lambda)=2^N$.

In the endomorphism complex of $E_i$ the commutator with $d_i$ kills
$\id$ and $B_i$ and sends the matrix units $e_{12}$ and $e_{11}$ to
$t_i\id$ and $t_iB_i$, respectively. These four matrices form a basis.
Hence the endomorphism complex of $E$ is a sum of $2^N$ copies, up to
parity shifts, of the Koszul complex on $t_1,\dots,t_N$ folded modulo
two. This sequence is regular, so its Koszul complex has cohomology
$K$ in just one degree. Consequently the target of
\[
  \HF^*_\chi(T_\lambda,T_\lambda)\longrightarrow
  H^*\End_{\MF(R,W)}(E)
\]
has dimension $2^N$ as well. If a class maps to zero, its induced action
after reduction modulo $\mathfrak m_R$ is zero. This action is composition
on $\HF^*_\chi(T_\lambda,T_\lambda)$, so evaluating at the unit recovers
the class. The map is injective and therefore an isomorphism.

Extend $\mathcal L$ to twisted complexes and to split-closures, that is,
idempotent completions, as Seidel \bothcite{Se08} does for
$A_\infty$-functors in Sections~(3l) and~(4c). With one argument fixed, the
class of objects on which $\mathcal L$ induces an isomorphism on morphism
cohomology is closed under shifts, under mapping cones by the five lemma,
and under direct summands. Starting from $(T_\lambda,T_\lambda)$, applying
this closure in each argument, and invoking split-generation of
$\Fuk_\chi(M)_0$ by $T_\lambda$, we find that $\mathcal L$ is
cohomologically fully faithful on $\Fuk_\chi(M)_0$. Since $\MF(R,W)$ embeds
cohomologically fully faithfully into its split-closure, morphism
cohomology between $\mathcal L(P)$ and $\mathcal L(Q)$ is computed directly
in $\MF(R,W)$:
\[
  \HF^*_\chi(P,Q)\cong
  H^*\Hom_{\MF(R,W)}\bigl(\mathcal L(P),\mathcal L(Q)\bigr).
\]

\textit{Step 3: conclusion.} By hypothesis, $\HF^*_\chi(P,P)\neq0$ and
$\HF^*_\chi(Q,Q)\neq0$, so full faithfulness implies that $\mathcal L(P)$
and $\mathcal L(Q)$ are nonzero in the homotopy category of $\MF(R,W)$.
Because $W(\lambda)=0$, the image of $W$ in $R$ lies in $\mathfrak m_R$.
Applying \Cref{lem:mf-nonorthogonality} to $\mathcal L(P)$ and
$\mathcal L(Q)$ gives $\HF^*_\chi(P,Q)\neq0$, so $P\cap Q\neq\varnothing$.

Now let $\phi$ be a Hamiltonian diffeomorphism of $M$. Transporting the
lift $\widetilde\chi_Q$ along a Hamiltonian isotopy from $\id_M$ to $\phi$
preserves $\chi$, the disc potential, and self-Floer cohomology, so the
pair $P$, $\phi(Q)$ satisfies the hypotheses of the theorem. The argument
above yields $\HF^*_\chi(P,\phi(Q))\neq0$ and hence
$P\cap\phi(Q)\neq\varnothing$.
\end{proof}

\Needspace{8\baselineskip}
\section{The equilateral-triangle Lagrangian and the antidiagonal sphere}\label{sec:local}

This section verifies the monotonicity of the two local models
$L_\triangle\subset(S^2)^3$ and $A\subset(S^2)^2$ and computes their
disc potentials and self-Floer cohomology for suitable twisting classes
(\Cref{lem:weighted-triangle,lem:edge}).

To compute self-Floer cohomology, we use the cohomological pearl complex of
Biran and Cornea \bothcite[-1.4cm]{BC09} weighted by a lift
$\widetilde\chi\in H^2(M,L;K^\times)$ of $\chi$. By Theorem~A(vi) of
\citep{BC09} its cohomology is isomorphic to $\HF^*_\chi(L,L)$. The
isomorphism is constructed by the method of Piunikhin, Salamon, and Schwarz
\bothcite[-0.7cm]{PSS96} in its Lagrangian form \bothcite{Al08} and holds for
coefficients in every commutative algebra over the group ring
$\Ftwo[H_2^D(M,L)]$, where $H_2^D(M,L)$ is the image of $\pi_2(M,L)$ in
$H_2(M,L;\Z)$. Here $K$ is such an algebra through $\widetilde\chi$. The weight
$b(u)\,a_L(\partial u)^{-1}$ of a capped strip $u$ is the value of
$\widetilde\chi$ on its class, so the conventions of \Cref{sec:intersection}
and of \citep{BC09} differ by rescaling each generator by the weight of its
capping.

\subsection{The equilateral-triangle Lagrangian and its minimal discs}%
\label{subsec:triangle-discs}

Write $X=(\CP^1)^3\cong(S^2)^3$, with area $4\pi$ on each factor, so that
$L_\triangle\subset X$. By Kapovich and Millson \bothcite{KM96} the diagonal
$\SO(3)$-action on $X$ is Hamiltonian with moment map
$(u_1,u_2,u_3)\mapsto u_1+u_2+u_3$, where $\mathfrak{so}(3)^*$ is
identified with $\R^3$. Its zero level $L_\triangle$ is a
free three-dimensional orbit and therefore a compact connected orientable
Lagrangian submanifold of $X$.

Writing $(z_1,z_2,z_3)$ for points of
$X=(\CP^1)^3$, consider the three complex diagonal hypersurfaces
\[
  D_1=\{z_2=z_3\},\qquad D_2=\{z_3=z_1\},\qquad D_3=\{z_1=z_2\}.
\]
Since any point $(u_1,u_2,u_3)\in L_\triangle$ satisfies $u_i\cdot u_j=-1/2$
for $i\neq j$, the Lagrangian $L_\triangle$ is disjoint from
$D_1\cup D_2\cup D_3$.

\begin{lemma}[Oakley \citep{Oa14}, Smith \citep{Sm20}]\label{lem:triangle-classes}
The relative Hurewicz map $\pi_2(X,L_\triangle)\to H_2(X,L_\triangle;\Z)$
is an isomorphism, and $H_2(X,L_\triangle;\Z)$ admits a $\Z$-basis
$B_1,B_2,B_3$ such that
\[
  B_i\cdot D_j=\delta_{ij},\qquad
  S_1=B_2+B_3,\quad S_2=B_3+B_1,\quad S_3=B_1+B_2.
\]
Each $B_i$ is represented by a holomorphic disc for the product complex
structure $J_0$, has symplectic area $2\pi$ and Maslov index $2$, and has
boundary generating $H_1(L_\triangle;\Z)\cong\Z/2$. For every class
$B\in H_2(X,L_\triangle;\Z)$,
\[
  \omega(B)=\pi\mu(B),\qquad \mu(B)=2\sum_{i=1}^3 B\cdot D_i.
\]
For $J_0$, the only classes represented by Maslov-two holomorphic discs are
$B_1,B_2,B_3$.
\end{lemma}

\begin{proof}
By Lemma~3.8 and Proposition~3.9 of \citep{Oa14}, the relative Hurewicz map
is an isomorphism, and $\pi_2(X,L_\triangle)$ is generated by $S_1,S_2,S_3$
and a class $\Sigma$, denoted $D$ there, subject to the single relation
$2\Sigma=S_1+S_2+S_3$. Put $B_i=\Sigma-S_i$. By Proposition~4.1 of \citep{Oa14}, $L_\triangle$ is monotone
with $\omega=\pi\mu$, and $\mu(\Sigma)=6$ and $\mu(S_i)=4$, so $\mu(B_i)=2$ and
$\omega(B_i)=2\pi$. By Proposition~4.3 there, each $B_i$ is represented by a
$J_0$-holomorphic disc, and by Proposition~4.2 there, $B_1,B_2,B_3$ are the
only classes of Maslov index $2$ with this property.

The definition of the $D_j$ gives $S_i\cdot D_j=1-\delta_{ij}$, so
$2\Sigma\cdot D_j=2$ and $B_i\cdot D_j=1-(1-\delta_{ij})=\delta_{ij}$. For
$\{i,j,k\}=\{1,2,3\}$ the relation gives $B_j+B_k=2\Sigma-S_j-S_k=S_i$ and hence
$\Sigma=B_1+B_2+B_3$. The classes $B_1,B_2,B_3$ therefore generate
$H_2(X,L_\triangle;\Z)$, and their intersection numbers with the $D_j$ show
that they are linearly independent. The homomorphisms $\mu$ and
$B\mapsto2\sum_iB\cdot D_i$ both take the value $2$ on each $B_i$, so they
are equal. Since $H_1(X;\Z)=0$, the boundary map
$H_2(X,L_\triangle;\Z)\to H_1(L_\triangle;\Z)\cong\Z/2$ is surjective. It
vanishes on each $S_i=B_j+B_k$, so it takes the same value on $B_1$, $B_2$,
and $B_3$, and this value is the generator.
\end{proof}

\Needspace{7\baselineskip}
In the notation of \citep{Sm20}, the classes $B_i$ form the basis of
Lemma~5.3.1 there, and by Proposition~5.2.2 and Lemma~5.3.2 there they are
represented by discs invariant under a one-parameter subgroup of $\SO(3)$.
The formula for $\mu$ has the same form as Lemma~3.1 of Auroux
\bothcite{Au07} for special Lagrangians in the complement of an
anticanonical divisor; here $D_1+D_2+D_3$ is anticanonical.

We now pass to regular $\omega$-compatible almost complex structures $J$
close to $J_0$. There is a $C^\infty$ neighborhood $\mathcal U$ of $J_0$
such that, for every $J\in\mathcal U$, any Maslov-two $J$-holomorphic disc
with boundary on $L_\triangle$ represents one of $B_1,B_2,B_3$. To see
this, suppose that a sequence of Maslov-two $J_\nu$-holomorphic discs with
$J_\nu\to J_0$ represented classes outside $\{B_1,B_2,B_3\}$. Gromov
compactness, as proved by Frauenfelder \bothcite{Fr08} in Theorem~3.3 and
Proposition~3.2, would yield a $J_0$-holomorphic stable disc of total area
$2\pi$ in a class
outside $\{B_1,B_2,B_3\}$. By monotonicity (\Cref{lem:triangle-classes}),
every nonconstant disc has area at least $2\pi$ and every nonconstant
sphere has area at least $4\pi$. The limit would therefore consist of a
single nonconstant $J_0$-holomorphic disc, possibly together with constant
components. By \Cref{lem:triangle-classes} the class of this disc belongs
to $\{B_1,B_2,B_3\}$, a contradiction.

Since $2\pi$ is the minimal positive area, every Maslov-two
$J$-holomorphic disc is simple for every $J$, the moduli space of such
discs in each class $B$ is compact, and for regular $J$ the mod-$2$ degree $n_B\in\Ftwo$ of
its boundary evaluation map to $L_\triangle$ is independent of
$J$ (Section~4.2, items~(2)--(5), of \citep{BC09}). The simplicity follows
from the decomposition theorem of Lazzarini \bothcite{La11} for discs, stated
as Theorem~3.3.1 of \citep{BC09}. Choosing a regular $J\in\mathcal U$ shows that
$n_B=0$ for every Maslov-two class $B\notin\{B_1,B_2,B_3\}$. Write
$n_i=n_{B_i}$ for $i=1,2,3$. Permutations of the three sphere factors are
symplectomorphisms of $X$ preserving $L_\triangle$ and acting transitively
on $\{B_1,B_2,B_3\}$ (compare Lemma~5.5.2 of \citep{Sm20}). By naturality
and invariance of these degrees, all three coincide:
\begin{equation}\label{eq:sym-degree}
  n_1=n_2=n_3=:n\in\Ftwo.
\end{equation}

\subsection{Floer cohomology of the equilateral-triangle Lagrangian}%
\label{subsec:triangle-hf}

This subsection computes the self-Floer cohomology of $L_\triangle$ for the twisting
classes that occur in \Cref{sec:proof}.

\begin{lemma}\label{lem:weighted-triangle}
Let $q_1,q_2,q_3\in K^\times$ satisfy
\[
  q_1^{-1}+q_2^{-1}+q_3^{-1}=0,
\]
and let $\chi\in H^2(X;K^\times)$ assign weight $q_i$ to $S_i$. Then
$L_\triangle$ admits a lift $\widetilde\chi\in H^2(X,L_\triangle;K^\times)$
of $\chi$ satisfying
\[
  m_0(L_\triangle)=0,\qquad
  \HF^*_\chi(L_\triangle,L_\triangle)\cong H^*(\RP^3;K)
\]
as $\Z/2$-graded $K$-vector spaces.
\end{lemma}

\begin{proof}
We first construct the lift. Let $c=\sqrt{q_1q_2q_3}\in K^\times$, which
exists because $K$ is algebraically closed, and put
$b_i=c/q_i\in K^\times$ for $i=1,2,3$. Then $b_jb_k=q_i$ whenever
$\{i,j,k\}=\{1,2,3\}$. By \Cref{lem:triangle-classes}, sending
$B_i\mapsto b_i$ defines a homomorphism $H_2(X,L_\triangle;\Z)\to K^\times$
extending $S_i\mapsto q_i$. Since $H_1(X,L_\triangle;\Z)=0$, the universal
coefficient theorem identifies $\Hom(H_2(X,L_\triangle;\Z),K^\times)$ with
$H^2(X,L_\triangle;K^\times)$, and this homomorphism is the desired lift
$\widetilde\chi\in H^2(X,L_\triangle;K^\times)$ of $\chi$. Since
$H_1(L_\triangle;\Z)\cong\Z/2$ and $K^\times$ has no $2$-torsion in
characteristic $2$, we have $H^1(L_\triangle;K^\times)=0$, so this lift is
unique. Furthermore,
\[
  b_1+b_2+b_3=c(q_1^{-1}+q_2^{-1}+q_3^{-1})=0.
\]
Using $n_B=0$ for $B\notin\{B_1,B_2,B_3\}$ and \eqref{eq:sym-degree}, the
disc potential is
\[
  m_0(L_\triangle)=\sum_{i=1}^3 n_i b_i=n(b_1+b_2+b_3)=0.
\]

It remains to compute $\HF^*_\chi(L_\triangle,L_\triangle)$. We show that
the weighted pearl differential vanishes for a perfect Morse function, by
means of the multiplicative structure of the Oh spectral sequence. We use
the pearl complex of Biran and Cornea \bothcite{BC12} with cohomological grading
$|x|=3-\operatorname{ind}(x)$. Under Poincar\'e duality, its classical
intersection product becomes the cup product. We work over
$K[s,s^{-1}]$ with a formal variable $s$ of cohomological degree $2$,
weighting each disc of class $B\in H_2(X,L_\triangle;\Z)$ by
$\widetilde\chi(B)\,s^{\mu(B)/2}$ as in equation~(9) of \citep{BC12}. The
chain-level differential is $d=\sum_{r\ge0}\partial_r\otimes s^r$, where
$\partial_0$ is the Morse differential and $\partial_r$ has cohomological
degree $1-2r$.

The associated Oh spectral sequence \bothcite{Oh96} has first page
\[
  E_1=H^*(L_\triangle;K)\otimes K[s,s^{-1}],\qquad
  H^*(L_\triangle;K)\cong K[a]/(a^4),\quad |a|=1,
\]
where $a\in H^1(L_\triangle;K)$ is the image of the nonzero class in
$H^1(L_\triangle;\Ftwo)$ under scalar extension. Write the $r$-th
spectral-sequence differential as $d_r=\delta_r\otimes s^r$, where
$\delta_r$ has cohomological degree $1-2r$.

The weights make $K[s,s^{-1}]$ a graded algebra over the ring
$\widetilde\Lambda^+$ of Section~2.1.2 of \citep{BC09}, which is spanned over
$\Ftwo$ by $1$ and by one formal symbol for each class $B$ with $\mu(B)>0$.
By Theorem~A(ii), (iv), and~(v) of \citep{BC09} the spectral sequence is
therefore multiplicative, so each $\delta_r$ is a derivation. The product on
the first page is the cup product, by Theorem~5 of Buhovsky
\bothcite{Bu10} for coefficients in $\Ftwo$. The argument below is that of
Lemma~5.1.1 of \citep{BC09} for $l=1$ and $N_L=2$; the proof of
Proposition~3.3.1 of \citep{BC12} notes that it extends to twisted
coefficients.

In the Maslov-two term there is a single nonconstant disc. Fixing one
boundary mark at a generic point, the other mark traces the boundary
of each such disc once. Its evaluation thus represents
$n_B\,\partial B$ modulo $2$, as in equation~(17) of \citep{BC12}.
Pairing with $a$ shows that $\delta_1(a)$ is the sum of
$n_B\langle a,\partial B\rangle\,\widetilde\chi(B)\cdot1$ over the classes
$B$ of Maslov index $2$, with $\partial B$ taken in
$H_1(L_\triangle;\Ftwo)$. Only $B_1,B_2,B_3$ contribute, and
$\langle a,\partial B_i\rangle=1$ because $\partial B_i$ is the nonzero
class. Hence
\[
  \delta_1(a)=\sum_{i=1}^3 n_i\langle a,\partial B_i\rangle b_i\cdot 1
  =n(b_1+b_2+b_3)\cdot 1=0.
\]
Because $a$ generates the algebra $H^*(L_\triangle;K)$ and $\delta_1$ is a
derivation, $\delta_1$ vanishes identically and $E_2=E_1$ as algebras.
Inductively, for every $r\ge2$, degree considerations place
$\delta_r(a)\in H^{2-2r}(L_\triangle;K)=0$, so the derivation property
forces $\delta_r=0$ on all of $E_r$.

Finally, choose a regular pearl datum with a perfect Morse function on
$\RP^3$ having a single critical point in each index $0,1,2,3$. Its Morse
differential $\partial_0$ vanishes over $K$. Hence
$\partial_1=\delta_1=0$, and then $\partial_2=\delta_2=0$. Every
operator $\partial_r$ with $r\ge3$ has cohomological degree $1-2r\le-5$ and
vanishes on a complex concentrated in degrees $0,1,2,3$. The pearl
differential is therefore zero over $K[s,s^{-1}]$ and remains zero after setting
$s=1$. This gives
$\HF^*_\chi(L_\triangle,L_\triangle)\cong H^*(\RP^3;K)$ as $\Z/2$-graded
$K$-vector spaces.
\end{proof}

\subsection{Floer cohomology of the antidiagonal sphere}%
\label{subsec:antidiagonal}

\begin{lemma}\label{lem:edge}
Give each factor of $S^2\times S^2$ area $4\pi$, and let
$\chi\in H^2(S^2\times S^2;K^\times)$ assign the same weight
$q\in K^\times$ to the two factor sphere classes. Then the antidiagonal
sphere $A=\{(a,-a):a\in S^2\}$ is a compact connected orientable monotone
Lagrangian with minimal Maslov number $4$, and it admits a lift
$\widetilde\chi\in H^2(S^2\times S^2,A;K^\times)$ of $\chi$ satisfying
\[
  m_0(A)=0,\qquad \HF^*_\chi(A,A)\cong H^*(S^2;K)
\]
as $\Z/2$-graded $K$-vector spaces.
\end{lemma}

\begin{proof}
The antipodal map $a\mapsto -a$ is an orientation-reversing isometry of
$S^2$ and therefore negates the round area form, so its graph $A\cong S^2$
is a compact connected orientable Lagrangian submanifold. Its fundamental
class maps to $S_1-S_2\in H_2(S^2\times S^2;\Z)$, on which $\chi$ evaluates
to $q\cdot q^{-1}=1$. Thus $\chi|_A$ is trivial, and $A$ admits a lift
$\widetilde\chi\in H^2(S^2\times S^2,A;K^\times)$ of $\chi$.

From the homotopy long exact sequence of $(S^2\times S^2,A)$ together with
$\pi_1(A)=0$, we obtain
\[
  \pi_2(S^2\times S^2,A)\cong
  \Z\langle S_1,S_2\rangle/\Z\langle S_1-S_2\rangle\cong\Z,
\]
generated by the image of $S_1$, which has area $4\pi$ and Maslov index
$2c_1(S_1)=4$. Hence $A$ is monotone with $\omega=\pi\mu$ and minimal
Maslov number $4$. Since there are no Maslov-two relative classes,
$m_0(A)=0$.

For the pearl complex, equip $S^2$ with a standard height function, which
is a perfect Morse function with one critical point of degree $0$ and one
of degree $2$. The Morse differential has degree $1$, and the pearl
operator that counts configurations of total Maslov index $4r$ has
cohomological degree $1-4r\le-3$ for $r\ge1$. Both vanish on a complex
concentrated in degrees $0$ and $2$. The pearl differential therefore
vanishes identically, both over $K[s,s^{-1}]$ and after setting $s=1$,
giving $\HF^*_\chi(A,A)\cong H^*(S^2;K)$.
\end{proof}

\Needspace{8\baselineskip}
\section{Proof of the main theorem}\label{sec:proof}

By \Cref{lem:cubic-reduction}, it suffices to construct an $S^2$-flow on a
nonempty loopless bridgeless cubic graph $G=(V,E)$. We use the notation
$H$, $M=(S^2)^H$, $L_V$, and $L_E$ of \Cref{sec:reduction}, and begin with
the twisting class.

The cycle space of $G$ over $\Ftwo$ is the $\Ftwo$-vector space of even
subgraphs of $G$ under symmetric difference. Since $G$ is nonempty, cubic,
and bridgeless, every edge lies in a circuit, so this space has dimension
$g\ge1$. Let $C_1,\dots,C_g$ be a basis of it, and choose an $\Ftwo$-basis
$\alpha_1,\dots,\alpha_g$ of the finite subfield $\mathbb F_{2^g}\subset K$.
For each edge $e\in E$, set
\[
  f_e=\sum_{j=1}^g \alpha_j\,\ind_{e\in C_j}\in\mathbb F_{2^g}\subset K.
\]
Every edge $e$ belongs to some circuit, and a circuit is the symmetric
difference of some of the $C_j$, so $e$ belongs to at least one $C_j$.
Hence the indicator vector
$(\ind_{e\in C_1},\dots,\ind_{e\in C_g})\in\Ftwo^g$ is nonzero, and
$\Ftwo$-linear independence of $\alpha_1,\dots,\alpha_g$ gives
$f_e\in K^\times$. At each vertex $v\in V$, every $C_j$ is an even subgraph
and has even incidence at $v$, so
\[
  \sum_{e\ni v}f_e=0.
\]

The function $f$ is thus a nowhere-zero flow on $G$ with values in the
elementary abelian $2$-group $\mathbb F_{2^g}$. Jaeger \bothcite{Ja79}
builds flows with values in such groups from even subgraphs in the same
manner. By his $8$-flow theorem there are three even subgraphs that
together cover $E$, so the values $f_e$ can also be chosen in $\mathbb F_8$.

Put $q_e=f_e^{-1}\in K^\times$ for every $e\in E$. On the symplectic
manifold $M=(S^2)^H$, assign weight $q_e$ to both half-edge sphere factors
$S_{v,e}$ and $S_{w,e}$ belonging to each edge $e\in E$ with ends $v$ and
$w$. This defines a twisting class $\chi\in H^2(M;K^\times)$.

\Needspace{11\baselineskip}
We verify that $L_V$ and $L_E$ satisfy all hypotheses of
\Cref{thm:intersection} for this twisting class $\chi$. Write
$L_V=\prod_{v\in V}L_{\triangle,v}$ and $L_E=\prod_{e\in E}A_e$, where
$L_{\triangle,v}$ is the copy of $L_\triangle$ in the three sphere factors
at $v$ and $A_e$ is the copy of $A$ in the two sphere factors at $e$. At
every vertex $v\in V$ with incident edges $e_1,e_2,e_3$, we have
\[
  q_{e_1}^{-1}+q_{e_2}^{-1}+q_{e_3}^{-1}=f_{e_1}+f_{e_2}+f_{e_3}=0,
\]
so \Cref{lem:weighted-triangle} applies to every factor $L_{\triangle,v}$
of $L_V$. On every edge $e\in E$, both half-edge sphere factors carry
weight $q_e$, so \Cref{lem:edge} applies to every factor $A_e$ of $L_E$.

Let $\chi_v\in H^2((S^2)^3;K^\times)$ denote the restriction of $\chi$ to
the vertex factor at $v\in V$, and let $\chi_e\in H^2((S^2)^2;K^\times)$
denote its restriction to the edge factor at $e\in E$, so that
$\chi=\prod_{v\in V}\pr_v^*\chi_v=\prod_{e\in E}\pr_e^*\chi_e$ under the
coordinate projections $\pr_v:M\to(S^2)^3$ and $\pr_e:M\to(S^2)^2$. Pulling
back the local lifts $\widetilde\chi_v\in H^2((S^2)^3,L_{\triangle,v};K^\times)$
of \Cref{lem:weighted-triangle} and
$\widetilde\chi_e\in H^2((S^2)^2,A_e;K^\times)$ of \Cref{lem:edge} along
the maps of pairs $\pr_v:(M,L_V)\to((S^2)^3,L_{\triangle,v})$ and
$\pr_e:(M,L_E)\to((S^2)^2,A_e)$ produces global lifts of $\chi$:
\begin{align*}
  \widetilde\chi_V&=\prod_{v\in V}\pr_v^*\widetilde\chi_v\in H^2(M,L_V;K^\times),\\
  \widetilde\chi_E&=\prod_{e\in E}\pr_e^*\widetilde\chi_e\in H^2(M,L_E;K^\times).
\end{align*}

The group $\pi_2$ of a product of pairs is the product of the groups $\pi_2$,
and all factors have monotonicity constant $\pi$. By
\Cref{lem:triangle-classes,lem:edge}, $L_V$ and $L_E$ are therefore compact
connected orientable monotone Lagrangians in $M$. The minimal Maslov number of $L_V$ is
$2$ and that of $L_E$ is $4$.

Choose regular data on each factor and take products. A disc or strip in $M$
is then a tuple of discs or strips in the factors. Its linearized operator is
the direct sum of those of the components, its index is the sum of their
indices, and its weight under $\widetilde\chi_V$ or $\widetilde\chi_E$ is the
product of their weights. By monotonicity and orientability a nonconstant
disc has Maslov index at least $2$, and for regular data a strip that is not
the trivial strip over a chord has index at least $1$. A Maslov-two disc is
therefore constant in all factors but one, and an index-one strip is trivial in
all factors but one, so the product data are regular in the indices used. Hence disc
potentials add, and the Floer complex is the tensor product over $K$ of the
Floer complexes of the factors. By the
K\"unneth formula for complexes over the field $K$,
\Cref{lem:weighted-triangle,lem:edge} yield
\begin{align*}
  m_0(L_V)&=m_0(L_E)=0,\\
  \HF^*_\chi(L_V,L_V)&\cong\bigotimes_{v\in V}H^*(\RP^3;K)\neq0,\\
  \HF^*_\chi(L_E,L_E)&\cong\bigotimes_{e\in E}H^*(S^2;K)\neq0.
\end{align*}

All hypotheses of \Cref{thm:intersection} hold for $P=L_V$ and $Q=L_E$ with
the common twisting class $\chi$. Therefore
\[
  \HF^*_\chi(L_V,L_E)\neq0,
\]
so $L_V\cap L_E\neq\varnothing$. By \Cref{sec:reduction}, any point of
$L_V\cap L_E$ yields an $S^2$-flow on $G$. This completes the proof of
\Cref{thm:main}.

\Needspace{8\baselineskip}
\section{Consequences}\label{sec:consequences}

\subsection{Prescribed edge rotations}\label{subsec:rotations}

The nondisplaceability statement of \Cref{thm:intersection} gives a version
of \Cref{thm:main} for cubic graphs in which the value of each edge is
rotated at its head by a prescribed element of $\SO(3)$.

\begin{corollary}\label{cor:gauge}
Let $G=(V,E)$ be a loopless bridgeless cubic graph with an arbitrary
orientation, and assign a rotation $h_e\in\SO(3)$ to each edge $e\in E$.
Then there exist unit vectors $x(e)\in S^2$ ($e\in E$) such that at every
vertex $v\in V$,
\[
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}h_e x(e)=0.
\]
\end{corollary}

\begin{proof}
If $E=\varnothing$ there is nothing to prove; assume $G$ is nonempty. For
each edge $e\in E$ oriented from $v$ to $w$, replace the antidiagonal
factor $A_e\subset S^2\times S^2$ by the twisted graph
\[
  A_{e,h}=\{(a,-h_ea):a\in S^2\}.
\]
Every rotation $h_e\in\SO(3)$ acts on $S^2$ as a Hamiltonian
diffeomorphism, generated by the height function along its rotation axis,
so $\id_{S^2}\times h_e$ is a Hamiltonian diffeomorphism of $S^2\times S^2$
carrying $A_e$ to $A_{e,h}$. Hence $L_{E,h}=\prod_{e\in E}A_{e,h}$ is the
image of $L_E$ under a Hamiltonian diffeomorphism of $M=(S^2)^H$. By the
last statement of \Cref{thm:intersection}, applied to the pair $(L_V,L_E)$
with the twisting class $\chi$ of \Cref{sec:proof}, we obtain
$L_V\cap L_{E,h}\neq\varnothing$. Setting $x(e)=u_{v,e}$ for a point
$u\in L_V\cap L_{E,h}$ gives $u_{w,e}=-h_ex(e)$, and the defining equation
of $L_V$ at each vertex yields the claimed conservation identity.
\end{proof}

In \Cref{cor:gauge} the group $\SO(3)$ cannot be replaced by
$\operatorname{O}(3)$. On the theta
graph, which consists of two vertices joined by three parallel edges, all
oriented in the same direction, the assignment $h_1=h_2=I$ and
$h_3=-I\in\operatorname{O}(3)\setminus\SO(3)$ gives the two equations
$x_1+x_2+x_3=0$ and $x_1+x_2-x_3=0$. They imply $x_3=0$ and have no
solution in unit vectors. Bouchet \bothcite{Bo83} studies flows on
bidirected graphs, and edge transformations $h_e\in\{\pm I\}$ describe unit
vector flows on such graphs.

\subsection{Real algebraic coordinates}\label{subsec:algebraic}

\begin{corollary}\label{cor:algebraic}
Every finite bridgeless graph admits an $S^2$-flow whose edge vectors have
coordinates in the field $\overline{\Q}\cap\R$ of real algebraic numbers.
\end{corollary}

\begin{proof}
Let $G=(V,E)$ be a bridgeless graph with a fixed orientation, and for each
$e\in E$ write
$x(e)=(x_{e,1},x_{e,2},x_{e,3})\in\R^3$. An $S^2$-flow is a solution to the
finite system of polynomial equations with integer coefficients given by
\eqref{eq:kirchhoff} together with
\[
  x_{e,1}^2+x_{e,2}^2+x_{e,3}^2=1\qquad(e\in E).
\]
By \Cref{thm:main}, this system has a solution in $\R^{3|E|}$. The field
$\overline{\Q}\cap\R$ is real closed, because it is algebraically closed in the real closed field
$\R$. By the Tarski transfer principle in
Chapter~5 of Bochnak, Coste, and Roy \bothcite{BCR98} a system of
polynomial equations with coefficients in a real closed field that has a
solution in a real closed extension has a solution in the field itself.
Hence the system also has a solution in $(\overline{\Q}\cap\R)^{3|E|}$.
\end{proof}

The cylindrical algebraic decomposition of Collins \bothcite{Co75} computes a
sample point in every cell of the solution set. For each bridgeless graph it
therefore produces an $S^2$-flow with exactly represented real algebraic
coordinates.

\Needspace{8\baselineskip}
\section{Constructible coordinates}\label{sec:conjecture}

\Cref{cor:algebraic} raises the question of how small a subfield of
$\overline{\Q}\cap\R$ suffices for the coordinates of an $S^2$-flow. Let
$\mathcal{R}_{\surd}\subset\overline{\Q}\cap\R$ denote the smallest
subfield of $\R$ closed under taking real square roots
$a\mapsto\sqrt{a}$ ($a\ge 0$); equivalently, $\mathcal{R}_{\surd}$ is the
field of real constructible numbers, whose elements lie in finite towers of
real quadratic extensions of $\Q$.

\begin{conjecture}[Constructible $S^2$-flow conjecture]\label{conj:constructible}
Every finite bridgeless graph admits an $S^2$-flow with coordinates in
$\mathcal{R}_{\surd}$.
\end{conjecture}

By the proof of \Cref{lem:cubic-reduction}, with a rational unit vector
such as $(1,0,0)$ assigned to each loop, \Cref{conj:constructible} is
equivalent to its restriction to finite loopless bridgeless cubic graphs.
Every bridgeless graph admitting a nowhere-zero $4$-flow, and in particular
every $3$-edge-colorable cubic graph, satisfies the conjecture over
$\Q(\sqrt{2})$, by the $S^2$-flow $(c_1,c_2,c_3)/\sqrt{2}$ recalled in the
introduction. The Petersen graph satisfies the conjecture as well. The
equiangular immersion in Proposition~2 of \citep{HMM26} gives an $S^2$-flow
on it for which an automorphism of order five of the graph acts on the values
as the rotation by $2\pi/5$ about an axis. The
components of its values perpendicular to the axis have length $1$,
$1/(2\sin(\pi/5))$, or $1/(2\sin(2\pi/5))$ and make angles with a fixed
direction that are multiples of $\pi/10$, so they have constructible
coordinates. The component along the axis is, up to sign,
$\sqrt{1-\rho^2}$, where $\rho$ is the length of the perpendicular
component, and is therefore constructible as well. For the $S^5$-flows of \citep{Ul26b}, the single quadratic
field $\Q(\sqrt{3})$ serves all bridgeless graphs. In
\Cref{conj:constructible} the tower of real quadratic extensions and its height
may depend on the graph.

\Needspace{7\baselineskip}


\begin{thebibliography}{GKMRR25}
\bibitem[Ab10]{Ab10}%
  M.~Abouzaid.
  \href{https://doi.org/10.1007/s10240-010-0028-5}{%
    \emph{A geometric criterion for generating the Fukaya category}}.
  Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{112} (2010), 191--240.
\bibitem[AS26]{AS26}%
  AI-Slop, communicated by N.~Ulyanov.
  \href{https://github.com/gexahedron/unit-vector-flows-lean}{%
    \emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs
    (unfurled edition)}}.
  Manuscript with a formalization in Lean~4 (2026).
\bibitem[Al08]{Al08}%
  P.~Albers.
  \href{https://doi.org/10.1093/imrn/rnm134}{%
    \emph{A Lagrangian Piunikhin--Salamon--Schwarz morphism and two
    comparison homomorphisms in Floer homology}}.
  Int. Math. Res. Not. IMRN \textbf{2008}, Art.~ID rnm134, 56~pp.
\bibitem[Au07]{Au07}%
  D.~Auroux.
  \href{https://arxiv.org/abs/0706.3207}{%
    \emph{Mirror symmetry and $T$-duality in the complement of an
    anticanonical divisor}}.
  J.~G\"okova Geom. Topol. GGT \textbf{1} (2007), 51--91.
\bibitem[AB00]{AB00}%
  L.~L.~Avramov and R.-O.~Buchweitz.
  \href{https://doi.org/10.1007/s002220000090}{%
    \emph{Support varieties and cohomology over complete intersections}}.
  Invent. Math. \textbf{142} (2000), 285--318.
\bibitem[BJJ83]{BJJ83}%
  J.-C.~Bermond, B.~Jackson and F.~Jaeger.
  \href{https://doi.org/10.1016/0095-8956(83)90056-4}{%
    \emph{Shortest coverings of graphs with cycles}}.
  J.~Combin. Theory Ser.~B \textbf{35} (1983), 297--308.
\bibitem[BC09]{BC09}%
  P.~Biran and O.~Cornea.
  \href{https://doi.org/10.2140/gt.2009.13.2881}{%
    \emph{Rigidity and uniruling for Lagrangian submanifolds}}.
  Geom. Topol. \textbf{13} (2009), 2881--2989.
\bibitem[BC12]{BC12}%
  P.~Biran and O.~Cornea.
  \href{https://doi.org/10.2140/gt.2012.16.963}{%
    \emph{Lagrangian topology and enumerative geometry}}.
  Geom. Topol. \textbf{16} (2012), 963--1052.
\bibitem[BCR98]{BCR98}%
  J.~Bochnak, M.~Coste and M.-F.~Roy.
  \href{https://doi.org/10.1007/978-3-662-03718-8}{%
    \emph{Real algebraic geometry}}.
  Ergeb. Math. Grenzgeb. (3), vol.~36, Springer-Verlag, Berlin, 1998.
\bibitem[Bo83]{Bo83}%
  A.~Bouchet.
  \href{https://doi.org/10.1016/0095-8956(83)90041-2}{%
    \emph{Nowhere-zero integral flows on a bidirected graph}}.
  J.~Combin. Theory Ser.~B \textbf{34} (1983), 279--292.
\bibitem[Bu10]{Bu10}%
  L.~Buhovsky.
  \href{https://doi.org/10.1142/S1793525310000240}{%
    \emph{The Maslov class of Lagrangian tori and quantum products in
    Floer cohomology}}.
  J.~Topol. Anal. \textbf{2} (2010), 57--75.
\bibitem[Ch04]{Ch04}%
  R.~Chiang.
  \href{https://doi.org/10.1155/S1073792804133102}{%
    \emph{New Lagrangian submanifolds of $\mathbb{CP}^n$}}.
  Int. Math. Res. Not. \textbf{2004}, no.~45, 2437--2441.
\bibitem[Cho08]{Cho08}%
  C.-H.~Cho.
  \href{https://doi.org/10.1016/j.geomphys.2008.06.003}{%
    \emph{Non-displaceable Lagrangian submanifolds and Floer cohomology
    with non-unitary line bundle}}.
  J.~Geom. Phys. \textbf{58} (2008), 1465--1476.
\bibitem[CHL17]{CHL17}%
  C.-H.~Cho, H.~Hong and S.-C.~Lau.
  \href{https://doi.org/10.4310/jdg/1493172094}{%
    \emph{Localized mirror functor for Lagrangian immersions, and
    homological mirror symmetry for $\mathbb{P}^1_{a,b,c}$}}.
  J.~Differential Geom. \textbf{106} (2017), 45--126.
\bibitem[CHL19]{CHL19}%
  C.-H.~Cho, H.~Hong and S.-C.~Lau.
  \href{https://doi.org/10.1016/j.geomphys.2018.11.006}{%
    \emph{Localized mirror functor constructed from a Lagrangian torus}}.
  J.~Geom. Phys. \textbf{136} (2019), 284--320.
\bibitem[CO06]{CO06}%
  C.-H.~Cho and Y.-G.~Oh.
  \href{https://doi.org/10.4310/AJM.2006.v10.n4.a10}{%
    \emph{Floer cohomology and disc instantons of Lagrangian torus fibers
    in Fano toric manifolds}}.
  Asian J.~Math. \textbf{10} (2006), 773--814.
\bibitem[Co75]{Co75}%
  G.~E.~Collins.
  \href{https://doi.org/10.1007/3-540-07407-4_17}{%
    \emph{Quantifier elimination for real closed fields by cylindrical
    algebraic decomposition}}.
  In \emph{Automata theory and formal languages}, Lecture Notes in
  Comput. Sci. \textbf{33}, Springer, Berlin, 1975, 134--183.
\bibitem[Dy11]{Dy11}%
  T.~Dyckerhoff.
  \href{https://doi.org/10.1215/00127094-1415869}{%
    \emph{Compact generators in categories of matrix factorizations}}.
  Duke Math.~J. \textbf{159} (2011), 223--274.
\bibitem[Ei80]{Ei80}%
  D.~Eisenbud.
  \href{https://doi.org/10.1090/S0002-9947-1980-0570778-7}{%
    \emph{Homological algebra on a complete intersection, with an
    application to group representations}}.
  Trans. Amer. Math. Soc. \textbf{260} (1980), 35--64.
\bibitem[EP09]{EP09}%
  M.~Entov and L.~Polterovich.
  \href{https://doi.org/10.1112/S0010437X0900400X}{%
    \emph{Rigid subsets of symplectic manifolds}}.
  Compos. Math. \textbf{145} (2009), 773--826.
\bibitem[EL15]{EL15}%
  J.~D.~Evans and Y.~Lekili.
  \href{https://doi.org/10.1007/s00029-014-0171-9}{%
    \emph{Floer cohomology of the Chiang Lagrangian}}.
  Selecta Math. (N.S.) \textbf{21} (2015), 1361--1404.
\bibitem[EL19]{EL19}%
  J.~D.~Evans and Y.~Lekili.
  \href{https://doi.org/10.1090/jams/909}{%
    \emph{Generating the Fukaya categories of Hamiltonian
    $G$-manifolds}}.
  J.~Amer. Math. Soc. \textbf{32} (2019), 119--162.
\bibitem[Fr08]{Fr08}%
  U.~Frauenfelder.
  \href{https://doi.org/10.1007/s11784-008-0078-1}{%
    \emph{Gromov convergence of pseudoholomorphic disks}}.
  J.~Fixed Point Theory Appl. \textbf{3} (2008), 215--271.
\bibitem[Fu02]{Fu02}%
  K.~Fukaya.
  \href{https://doi.org/10.1090/conm/309/05341}{%
    \emph{Floer homology for families---a progress report}}.
  In \emph{Integrable systems, topology, and physics}, Contemp. Math.
  \textbf{309}, Amer. Math. Soc., Providence, RI, 2002, 33--68.
\bibitem[GKMRR25]{GKMRR25}%
  L.~G\'aborik, S.~Kurz, G.~Mazzuoccolo, J.~Rajn\'ik and F.~Rieg.
  \href{https://arxiv.org/abs/2510.22234}{%
    \emph{Manhattan and Chebyshev flows}}.
  arXiv:2510.22234 (2025).
\bibitem[HMM26]{HMM26}%
  H.~Houdrouge, B.~Miraftab and P.~Morin.
  \href{https://arxiv.org/abs/2602.21526}{%
    \emph{2-dimensional unit vector flows}}.
  arXiv:2602.21526 (2026).
\bibitem[Ja79]{Ja79}%
  F.~Jaeger.
  \href{https://doi.org/10.1016/0095-8956(79)90057-1}{%
    \emph{Flows and generalized coloring theorems in graphs}}.
  J.~Combin. Theory Ser.~B \textbf{26} (1979), 205--216.
\bibitem[Ja07]{Ja07}%
  K.~Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{%
    \emph{Unit vector flows}}.
  Open Problem Garden, posted by M.~DeVos (2007).
\bibitem[KM96]{KM96}%
  M.~Kapovich and J.~J.~Millson.
  \href{https://doi.org/10.4310/jdg/1214459218}{%
    \emph{The symplectic geometry of polygons in Euclidean space}}.
  J.~Differential Geom. \textbf{44} (1996), 479--513.
\bibitem[Ln15]{Ln15}%
  J.~Lane.
  \href{https://doi.org/10.3842/SIGMA.2015.062}{%
    \emph{Topological monodromy of an integrable Heisenberg spin chain}}.
  SIGMA \textbf{11} (2015), 062, 18~pp.
\bibitem[La11]{La11}%
  L.~Lazzarini.
  \href{https://doi.org/10.1007/s11784-010-0004-1}{%
    \emph{Relative frames on $J$-holomorphic curves}}.
  J.~Fixed Point Theory Appl. \textbf{9} (2011), 213--256.
\bibitem[LLLS26a]{LLLS26a}%
  C.~Li, J.~Li, R.~Luo and B.~Su.
  \href{https://arxiv.org/abs/2601.12036}{%
    \emph{High-dimensional $p$-normed flows}}.
  arXiv:2601.12036 (2026).
\bibitem[LLLS26b]{LLLS26b}%
  C.~Li, J.~Li, R.~Luo and B.~Su.
  \href{https://arxiv.org/abs/2608.18725}{%
    \emph{Reduction operations and characterizations of $S^1$-flows
    in graphs}}.
  arXiv:2608.18725 (2026).
\bibitem[MMRT23]{MMRT23}%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://doi.org/10.1007/s40879-023-00694-1}{%
    \emph{On $d$-dimensional nowhere-zero $r$-flows on a graph}}.
  Eur.~J.~Math. \textbf{9} (2023), Article~101.
\bibitem[MMRT24]{MMRT24}%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://doi.org/10.1002/jgt.23075}{%
    \emph{A lower bound for the complex flow number of a graph:
    a geometric approach}}.
  J.~Graph Theory \textbf{106} (2024), 239--256.
\bibitem[MMRT26]{MMRT26}%
  D.~Mattiolo, G.~Mazzuoccolo, J.~Rajn\'ik and G.~Tabarelli.
  \href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p376.pdf}{%
    \emph{Geometric description of $d$-dimensional flows of a graph}}.
  Australas.~J.~Combin. \textbf{94} (2026), 376--384.
\bibitem[MR26]{MR26}%
  D.~Mattiolo and J.~Rajn\'ik.
  \href{https://arxiv.org/abs/2607.29127}{%
    \emph{On the $2$-dimensional flow number of the Flower snarks}}.
  arXiv:2607.29127 (2026).
\bibitem[Oa14]{Oa14}%
  J.~Oakley.
  \href{https://openscholar.uga.edu/record/18329}{%
    \emph{Lagrangian submanifolds of products of spheres}}.
  Ph.D. thesis, University of Georgia, 2014.
\bibitem[Oh93]{Oh93}%
  Y.-G.~Oh.
  \href{https://doi.org/10.1002/cpa.3160460702}{%
    \emph{Floer cohomology of Lagrangian intersections and
    pseudo-holomorphic disks.~I}}.
  Comm. Pure Appl. Math. \textbf{46} (1993), 949--993.
\bibitem[Oh95]{Oh95}%
  Y.-G.~Oh.
  \href{https://doi.org/10.1002/cpa.3160481104}{%
    \emph{Addendum to ``Floer cohomology of Lagrangian intersections and
    pseudo-holomorphic disks.~I''}}.
  Comm. Pure Appl. Math. \textbf{48} (1995), 1299--1302.
\bibitem[Oh96]{Oh96}%
  Y.-G.~Oh.
  \href{https://doi.org/10.1155/S1073792896000219}{%
    \emph{Floer cohomology, spectral sequences, and the Maslov class of
    Lagrangian embeddings}}.
  Int. Math. Res. Not. \textbf{1996}, no.~7, 305--346.
\bibitem[PSS96]{PSS96}%
  S.~Piunikhin, D.~Salamon and M.~Schwarz.
  \emph{Symplectic Floer--Donaldson theory and quantum cohomology}.
  In \emph{Contact and symplectic geometry}, Publ. Newton Inst.
  \textbf{8}, Cambridge University Press, Cambridge, 1996, 171--200.
\bibitem[Se08]{Se08}%
  P.~Seidel.
  \href{https://doi.org/10.4171/063}{%
    \emph{Fukaya categories and Picard--Lefschetz theory}}.
  Zurich Lectures in Advanced Mathematics, European Mathematical
  Society, Z\"urich, 2008.
\bibitem[Sh16]{Sh16}%
  N.~Sheridan.
  \href{https://doi.org/10.1007/s10240-016-0082-8}{%
    \emph{On the Fukaya category of a Fano hypersurface in projective
    space}}.
  Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{124} (2016), 165--317.
\bibitem[Sm20]{Sm20}%
  J.~Smith.
  \href{https://doi.org/10.1007/s00029-020-00575-5}{%
    \emph{Discrete and continuous symmetries in monotone Floer theory}}.
  Selecta Math. (N.S.) \textbf{26} (2020), Paper No.~47, 65~pp.
\bibitem[Sm26]{Sm26}%
  J.~Smith.
  \href{https://doi.org/10.3842/SIGMA.2026.013}{%
    \emph{Hochschild cohomology of the Fukaya category via Floer
    cohomology with coefficients}}.
  SIGMA \textbf{22} (2026), 013, 74~pp.
\bibitem[Th14]{Th14}%
  C.~Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{%
    \emph{Group flow, complex flow, unit vector flow, and the
    $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.
\bibitem[Tu54]{Tu54}%
  W.~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{%
    \emph{A contribution to the theory of chromatic polynomials}}.
  Canad.~J.~Math. \textbf{6} (1954), 80--91.
\bibitem[Ul26a]{Ul26a}%
  N.~Ulyanov.
  \href{https://arxiv.org/abs/2603.23328}{%
    \emph{Graph Puzzles II.1: Counterexamples to Jain's second unit
    vector flows conjecture}}.
  arXiv:2603.23328 (2026).
\bibitem[Ul26b]{Ul26b}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04260}{%
    \emph{Graph Puzzles II.3-preview: $S^5$-flows on bridgeless graphs}}.
  Hexagon preprint 2612.04260 (2026).
\bibitem[Ul26c]{Ul26c}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04262}{%
    \emph{Graph Puzzles II.4-preview: Jain's Second Unit Vector Flows
    Conjecture Is Infinitely False}}.
  Hexagon preprint 2612.04262 (2026).
\bibitem[Ul26d]{Ul26d}%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.01302}{%
    \emph{Graph Puzzles V.2-preview: The complex flow number of the Petersen
    graph}}.
  Hexagon preprint 2612.01302 (2026).
\bibitem[WCLZ15]{WCLZ15}%
  Y.~Wang, J.~Cheng, R.~Luo and C.-Q.~Zhang.
  \href{https://doi.org/10.1137/151006329}{%
    \emph{Vector flows and integer flows}}.
  SIAM J.~Discrete Math. \textbf{29} (2015), 2166--2178.
\end{thebibliography}
\end{document}